\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=15pt,headsep=15pt]{geometry}
\usepackage{amsmath,mathtools,amsthm}
\usepackage{newtxtext}
\usepackage{newtxmath}
\usepackage{microtype,booktabs,array,enumitem,xcolor,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{RGB}{24,62,91}
\definecolor{accent}{RGB}{23,91,95}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Mingzheng Lu},
  pdftitle={Finite Satisfiability of Propositional Dynamic Logic with Intersection and Converse},
  pdfsubject={Finite model theory and computational logic},
  pdfkeywords={ICPDL, finite satisfiability, program intersection, free groups, two-way alternating automata},
  bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\setlist[enumerate,itemize]{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\EXPT}{\mathsf{EXPTIME}}
\newcommand{\DEXPT}{\mathsf{2EXPTIME}}
\newcommand{\icDT}{\mathsf{DTIME}}
\newcommand{\icAS}{\mathsf{ASPACE}}
\newcommand{\icseq}{\mathbin{;}}
\newcommand{\icone}{\mathbf{1}}
\newcommand{\icinv}{^{-1}}
\newcommand{\icdia}[1]{\langle #1\rangle}
\newcommand{\iceval}[1]{[\![#1]\!]}
\newcommand{\iciw}{\operatorname{iw}}
\newcommand{\icIW}{\operatorname{IW}}
\newcommand{\icLP}{\operatorname{loop}}
\newcommand{\icPos}{\mathsf{in}}
\newcommand{\icOut}{\mathsf{out}}
\newcommand{\icHit}{\mathsf{Hit}}
\newcommand{\icBad}{\mathsf{Bad}}
\newcommand{\icPre}{\operatorname{Pre}}
\newcommand{\icBool}{\mathsf{Bool}}
\newcommand{\ictick}{\mathsf{tick}}
\newcommand{\clF}{\mathcal C_F}
\newcommand{\icproj}[2]{\pi_{#1,#2}}
\newcommand{\icbase}{\mathcal M}
\newcommand{\mdl}{\mathfrak A}
\newcommand{\icaut}{\mathcal A}
\newcommand{\icLast}{\mathsf{Last}}
\newcommand{\icZero}{\mathsf{Zero}}
\newcommand{\icSame}{\mathsf{Same}}
\newcommand{\icInit}{\mathsf{Init}}
\newcommand{\icblank}{\mathsf{blank}}
\newcommand{\icrules}{\mathcal D}
\newcommand{\icfw}{\mathsf{Fwd}}
\newcommand{\icdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\icsect}[1]{Section~\ref{#1}}
\newcommand{\appx}[1]{Appendix~\ref{#1}}
\newcommand{\icthm}[1]{Theorem~\ref{#1}}
\newcommand{\iclem}[1]{Lemma~\ref{#1}}
\newcommand{\propn}[1]{Proposition~\ref{#1}}
\newcommand{\iccor}[1]{Corollary~\ref{#1}}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}

\title{\vspace{-1.4em}\LARGE\bfseries
  Finite Satisfiability of Propositional Dynamic Logic\\[3pt]
  with Intersection and Converse}
\author{Mingzheng Lu\\[3pt]
  \small School of Philosophy, Beijing Normal University}
\date{21 December 2026}

\begin{document}
\maketitle
\vspace{-1.25em}
\begin{abstract}
A program intersection can require two executions to end at the same
world. Unravelling a model can destroy such an equality, and taking a
finite quotient can create one. We prove that finite satisfiability for
propositional dynamic logic with intersection and converse is
\(\DEXPT\)-complete. The lower bound holds without converse. At every
fixed intersection width the problem is \(\EXPT\)-complete, including
the case of unrestricted loop tests with converse.

We encode positive witnesses in a forest over a finite labelled graph.
For negative requirements we augment finite control graphs with reverse
transitions. The resulting sets of free-group displacements are finite
unions of translated products of finitely generated subgroups. The
Ribes--Zalesskii theorem then gives one finite quotient preserving all
negative requirements, even when iteration and intersection alternate.
A two-way alternating co-B\"uchi automaton checks the finite graph
without constructing this quotient. For input length \(n\) and
intersection width \(w\) the resulting time bound is
\(2^{(1+n/w)^{O(w)}}\). A linear-size encoding of alternating
computations rules out \(2^{2^{o(n)}}\) deterministic time.
\end{abstract}

\begin{center}\small
\end{center}
\section{Introduction}\label{sec:intro}

Consider the formula
\begin{equation}\label{eq:inf}
 [a^*]\bigl(\icdia a\top\ \land\
       \neg\icdia{(a\icseq a^*)\cap\icone}\top\bigr),
       \qquad \icone=\top?.
\end{equation}
It holds at zero on the successor structure of the natural numbers.
In a finite model we could keep taking successors from the initial world.
Some reachable world would repeat, contradicting the second conjunct at
that world. Thus the distinction between finite and arbitrary models
already arises for a single action and a return test.

In propositional dynamic logic (PDL) \cite{FL}, a program denotes a binary
relation. Intersection of programs asks for agreement of both endpoints
of two executions. It makes the finite problem sensitive to identifications
of distant worlds. For instance, two paths may witness
\(\icdia{(a\icseq b)\cap c}\top\) before unravelling and have no common
endpoint afterwards. Conversely, closing a long path into a cycle can
invalidate a negative return test as in~\eqref{eq:inf}.

\smallhead{Prior results}
Danecki \cite{Danecki} established decidability of satisfiability for
PDL with intersection (IPDL). Lange and Lutz \cite{LL} proved a
double-exponential lower bound for IPDL. G\"oller, Lohrey and Lutz \cite{GLL}
proved \(\DEXPT\)-completeness for satisfiability with both intersection
and converse (ICPDL), and \(\EXPT\)-completeness at fixed intersection
width. These results concern unrestricted models. G\"oller
\cite[Section~3.8]{Goeller} singled out the finite problem, recording
the double-exponential lower bound and the open decidability question
already for IPDL.

A particularly instructive fragment adds the formula
\(\icLP(\alpha)\), true at \(x\) if \((x,x)\in\iceval{\alpha}\).
Bednarczyk and Swoboda \cite{BS} obtained an exponential-time decision
procedure, also with converse, allowing unrestricted positive loops and
restricting negated non-atomic loops in negation normal form to
\(\icLP(\alpha^+)\), where \(\alpha^+=\alpha\icseq\alpha^*\).
Their construction uses cactus-like unravellings and a condition for
folding them into finite models. The return tests treated here may have
either polarity and arbitrary program arguments. Our construction also
treats intersections between two arbitrary programs.

\smallhead{Results}
We use explicit syntax trees. Programs may contain tests of arbitrary
formulas, including formulas with further modalities. Atomic relations
are unrestricted. The width of an intersection is the sum of the two
widths, and a test contributes one to the program containing it. We
take the maximum over all program occurrences, including those inside
tests. Precise conventions are given in \icsect{sec:language}.

\begin{theorem}\label{thm:main}
Finite satisfiability for ICPDL and for IPDL is \(\DEXPT\)-complete.
For each fixed \(k\ge1\), finite satisfiability for ICPDL of intersection
width at most \(k\) is \(\EXPT\)-complete. All completeness statements
use polynomial-time many-one reductions.
\end{theorem}

\begin{corollary}\label{cor:loop}
Finite satisfiability for PDL with loop tests, with or without converse,
is \(\EXPT\)-complete. Loop formulas can be nested and negated freely.
\end{corollary}

\begin{theorem}\label{thm:quant}
For length \(n\) and intersection width \(w\), finite satisfiability
for ICPDL is decidable in deterministic time
\[
                   2^{(1+n/w)^{O(w)}}\le 2^{2^{O(n)}}.
\]
On a deterministic multitape Turing machine no
\(2^{2^{o(n)}}\)-time algorithm exists for the full problem.
For every fixed \(k\ge1\) there is no \(2^{o(n^k)}\)-time algorithm
on inputs of width at most \(k\). These lower bounds hold with one action,
without converse, and with propositional tests.
\end{theorem}

\smallhead{The construction}
We represent a finite model by a finite graph of bags, each with three
positions. Put a distinct free generator on each actual edge of the
graph. Keeping track of the product of the traversed generators yields
a forest of bags. The construction of the graph ensures that every
true diamond has witnesses in the forest, starting at every copy of
its source. These executions survive projection to any finite group
quotient.

For a false diamond we need to exclude coincidences that may arise
only after projection. We compute a second set of displacements by
adding reverse steps to selected transitions at each stage of program
composition. Two properties are crucial. First, in a suitable marking
these steps do not change any finite-quotient image of the machine at
that stage. Second, the displacements belong to a class of sets to
which the product theorem of Ribes and Zalesskii \cite{RZ} applies.

The main induction starts with a \emph{prescribed} finite quotient.
At an intersection it first refines this quotient to eliminate
collisions in any prescribed coset without a common displacement.
Only then does it apply the induction hypothesis to the operands.
At a star the very same refinement works for all iteration counts.
This order of quantifiers yields one finite quotient for the entire
list of prohibitions.

We give the graph construction and the two machines in
Sections~\ref{sec:language}--\ref{sec:reverse}. The common quotient
and the finite graph criterion are proved in \icsect{sec:common}.
Sections~\ref{sec:auto} and~\ref{sec:size} turn that criterion into an
explicit decision procedure using Boja\'nczyk's finite graph theorem
\cite{Boj}. Sections~\ref{sec:lower} and~\ref{sec:linear} establish the
lower bounds. \appx{app:stable} characterizes exactly the displacements
that persist under finite refinement. \appx{app:width} gives a lower
bound for varying width.

\section{Programs and finite graphs of bags}\label{sec:language}

\subsection{Syntax, semantics and size}

Let \(p\) range over propositions and \(a\) over atomic actions.
Formulas and programs are finite expressions generated together by
\[
\begin{aligned}
 \theta &::=\top\mid p\mid\neg\theta\mid\theta\land\theta
                      \mid\icdia{\rho}\theta,\\
 \rho &::=a\mid\theta?\mid\rho\icinv\mid \rho\cup\rho
           \mid\rho\icseq\rho\mid\rho\cap\rho\mid\rho^* .
\end{aligned}
\]
A model has a nonempty set \(W\) of worlds, a subset of \(W\) for
each proposition, and a binary relation on \(W\) for each action.
Write \(\iceval{\rho}\) for the relation of a program.
A test \(\theta?\) is the identity restricted to the truth set of
\(\theta\). The remaining operations are converse, union, composition
in order of execution, intersection and reflexive transitive closure.
In particular,
\[
 x\,\iceval{\alpha\icseq\beta}\,z\iff
       \exists y\ (x\,\iceval{\alpha}\,y\land y\,\iceval{\beta}\,z),
 \qquad
 \iceval{\alpha^*}=\bigcup_{r\ge0}\iceval{\alpha}^{\,r}.
\]
The zeroth power is the identity. Boolean connectives have their usual
meaning and \(x\models\icdia{\rho}\psi\) if some \(y\) with
\(x\,\iceval{\rho}\,y\) satisfies \(\psi\).
We use \([\rho]\psi=\neg\icdia{\rho}\neg\psi\).
Finite satisfiability asks whether the input formula \(\varphi\)
holds at some world of some finite model. IPDL omits converse.

Following the program measure of \cite[Section~3.3]{GLL}, set
\begin{align*}
 \iciw(a)=\iciw(\theta?)&=1, &
 \iciw(\alpha^*)=\iciw(\alpha\icinv)&=\iciw(\alpha),\\
 \iciw(\alpha\cup\beta)=\iciw(\alpha\icseq\beta)
    &=\max\{\iciw(\alpha),\iciw(\beta)\},&
 \iciw(\alpha\cap\beta)&=\iciw(\alpha)+\iciw(\beta).
\end{align*}
We write \(w=\icIW(\varphi)\) for the maximum of 1 and the widths of
all program occurrences in \(\varphi\). A program inside the formula
of a test is included separately in this maximum. For example,
\((a\cap b)\icseq(c\cap d)\) has width two, whereas
\((a\cap b)\cap(c\cap d)\) has width four.

The length \(n\) counts the ordinary syntax tree over a fixed alphabet
with binary names for propositions and actions. Exponents denoting
finite powers stand for explicit repetitions. In particular \(1\le w\le n\).
We may push converse to atomic actions by traversing the tree with a
direction bit, reversing the order of composition when appropriate.
The converse of a test is the test itself. This changes size by at most
a constant factor and preserves width.

\subsection{Freezing tests}\label{sec:freeze}

Introduce a unary bit \(P_\theta\) for every formula occurrence in
\(\varphi\), including occurrences in tests. All occurrences of the same
proposition share a bit. In a program \(\rho\), replace every test
\(\eta?\) encountered by \(P_\eta?\), treating that test as a leaf.
Write \(\widehat\rho\) for the result. The conditions on the formula
inside the test will be imposed separately.

\begin{lemma}[Truth recovery]\label{lem:freeze}
Suppose a structure carrying the bits satisfies the Boolean truth
tables at all worlds and, for each \(\chi=\icdia{\rho}\psi\), satisfies
\begin{equation}\label{eq:truth}
 P_\chi(x)\iff \exists y\
   \bigl(x\,\iceval{\widehat\rho}\,y\land P_\psi(y)\bigr)
 \qquad\text{at all }x .
\end{equation}
Interpreting each proposition \(p\) by its bit \(P_p\) then gives
\(P_\theta(x)\iff x\models\theta\) for every occurrence \(\theta\).
\end{lemma}
\begin{proof}
Use simultaneous structural induction on formulas and programs.
In a test, the formula tested is a proper subexpression, so the
diagonal relation selected by the bit is correct. The program
operations preserve equality, including equality of all finite powers.
At a diamond the program and the postcondition have therefore both
been recovered, and \eqref{eq:truth} gives the desired assertion.
\end{proof}

We will use the following elementary preservation fact repeatedly.
A map that takes each atomic step to a step of the same name and
preserves true test bits takes executions of frozen programs to
executions with the corresponding endpoints. This follows by
induction. At an intersection both witnesses have the same endpoint
images, and at a star the map applies to a finite sequence of
intermediate worlds. Freezing permits this argument even when the
original test contains negated modalities. We suppress hats in
arguments with fixed bits.

\subsection{Three positions per bag}

A \emph{base graph} \(H\) is a finite nonempty directed multigraph
with vertex set \(V\) and edge set \(E\). Vertices are called bags.
Loops and distinct edges with identical labels and endpoints are
allowed. Write \(I=\{1,2,3\}\) and \(X=V\times I\). The elements of
\(X\) are positions. A bag \(x\) carries the bits \(P_{\theta,i}(x)\)
and \(A^a_{ij}(x)\) for \(i,j\in I\). Each edge \(e:x\to y\) carries
a set \(J_e\subseteq I\times I\). More bits will be added in
\icsect{sec:reverse}.

On the positions of any such graph \(K\), finite or infinite, define
\begin{align}
 D_K &=\{((x,i),(y,j)):\text{some }e:x\to y\text{ has }(i,j)\in J_e\},
 \nonumber\\
 A_{a,K} &= \{((x,i),(x,j)):A^a_{ij}(x)\}, \nonumber\\
 C_K &=(D_K\cup D_K\icinv)^*,\qquad
       a^\natural_K=C_K\icseq A_{a,K}\icseq C_K .
 \label{eq:action}
\end{align}
Write \(\icbase(K)\) for the resulting position structure, interpreting
\(a\) by \(a^\natural_K\) and reading bits at the position itself.
The equivalence relation \(C_K\) is used only to realize atomic
actions. Equality always means equality of the actual positions.
In particular a test does not move between equivalent positions.
We impose no agreement of bits along \(C_K\) on arbitrary base graphs.

Substituting the expression for \(a^\natural_K\) for each action of a
frozen program gives its \emph{expansion}. Its basic steps are \(D\),
\(A_a\), their converses and bit tests. This substitution has constant
cost per action and preserves width. We use the same letter for a
program and its expansion when evaluating it on positions.

\subsection{Lifts and displacement matrices}\label{sec:lifts}

Let \(F=F(E)\) be the free group with a distinct generator for each
edge of \(H\). Traversing \(e\) forwards reads \(e\), and traversing
the same edge backwards reads \(e\icinv\). A step inside a bag reads
the identity \(1\). Two opposite directed edges of the base graph
still give two independent generators.

Throughout, a \emph{kernel} is a finite-index normal subgroup of \(F\),
possibly \(F\) itself. Write \(\pi_N:F\to F/N\) and
\(\icproj{M}{N}:F/M\to F/N\) for the quotient maps when \(M\le N\).
We call \(M\) finer than \(N\). The intersection of finitely many
kernels is a kernel, by taking the diagonal map into the product
of the corresponding quotients.

For \(G=F\) or \(G=F/N\) put a copy \((x,g)\) of each bag over each
\(g\in G\). Each edge \(e:x\to y\) gives all edges
\begin{equation}\label{eq:lift}
                  (x,g)\longrightarrow(y,g\bar e),
\end{equation}
where \(\bar e=e\) in \(F\) and \(\bar e=\pi_N(e)\) in \(F/N\).
All bits and edge labels are pulled back from \(H\). Denote the
free lift by \(H[\infty]\), and the lift for \(F/N\) by \(H[N]\).
In particular \(H[F]\) is naturally \(H\). For \(s=(x,i)\) write
\((s,g)\) for position \(i\) of \((x,g)\).

\begin{lemma}\label{lem:forest}
A walk specifying actual edges and directions lifts uniquely from a
given copy of its starting bag. The underlying undirected multigraph of
\(H[\infty]\) is a forest. Left multiplication by any group element
acts by automorphisms of each lift and its position structure.
\end{lemma}
\begin{proof}
A forward step multiplies on the right by \(\bar e\), and a backward
step by \(\bar e\icinv\). Consecutive inverse letters must traverse the
same lifted edge out and back. A nonempty closed walk in the free lift
without an immediate reversal would thus give a nonempty reduced word
equal to \(1\), which is impossible. This also rules out a loop and a
cycle of two distinct edges. Finally \(h(g\bar e)=(hg)\bar e\), and
labels are pulled back.
\end{proof}

For each expanded program \(\rho\) define an \(X\)-by-\(X\) matrix
of subsets of \(G\) by
\[
       (R_\rho^G)_{st}
          =\{g:(s,1)\,\iceval{\rho}\,(t,g)\}.
\]
Write \(R_\rho[\infty]=R_\rho^F\) and \(R_\rho[N]=R_\rho^{F/N}\).
By \iclem{lem:forest},
\begin{equation}\label{eq:translate}
       (s,h)\,\iceval{\rho}\,(t,k)
        \quad\Longleftrightarrow\quad h\icinv k\in(R_\rho^G)_{st}.
\end{equation}
Thus the indices \(s,t\) record both base bags and position numbers.
The group element records the remaining information about the endpoint.

For \(U,V\subseteq G\), let \(UV=\{uv:u\in U,v\in V\}\).
Use entrywise union and intersection, and put
\begin{equation}\label{eq:matrix}
 (AB)_{st}=\bigcup_{u\in X}A_{su}B_{ut},\qquad
 (A^\smile)_{st}=(A_{ts})\icinv,\qquad
 A^*=\bigcup_{r\ge0} A^r .
\end{equation}
Here \(A^0\) has \(\{1\}\) on the diagonal and empty sets elsewhere.

\begin{lemma}\label{lem:matrix}
Displacement matrices interpret composition, converse and iteration
by the operations in \eqref{eq:matrix} and interpret union and
intersection entrywise. Direct images under group homomorphisms
commute with union, multiplication, converse and star. For intersection
and for projection between lifts we have
\begin{align}
 \pi(A\cap B)&\subseteq\pi A\cap\pi B,\label{eq:image}\\
 \pi_N R_\rho[\infty]&\subseteq R_\rho[N],\qquad
 \icproj{M}{N}R_\rho[M]\subseteq R_\rho[N]\quad(M\le N).
 \label{eq:mon}
\end{align}
\end{lemma}
\begin{proof}
To compose a run ending at \((u,g)\) with one from \((u,1)\) to
\((t,h)\), left translate the second by \(g\). The endpoint is
\((t,gh)\). Splitting a composite run and translating its suffix by
\(g\icinv\) proves the converse. Reversing a run and translating its
new starting coordinate to \(1\) gives the transpose and inverse.
Finite powers give iteration, including zero steps. The remaining
two operations follow from equality of both endpoints.
A homomorphism commutes with products and inverses, and direct image
commutes with arbitrary unions, hence with the union of all powers.
A common element has a common image, giving \eqref{eq:image}.
The projections preserve all basic steps and test bits, giving
\eqref{eq:mon} by the preservation fact in \icsect{sec:freeze}.
\end{proof}

\section{Lifting positive witnesses}\label{sec:witness}

The purpose of the three positions is to keep all occurrences of a
shared endpoint connected during a lift. The next lemma is the only
place where a particular shape of the base graph is needed.

\begin{lemma}[Witness graph]\label{lem:witness}
If \(\mdl,v_*\models\varphi\) and \(\mdl\) is finite, there are
a finite base graph \(H\), a root bag \(x_*\), and a map
\(\tau:X\to W^{\mdl}\) with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each formula bit at \(s\) is its truth value at \(\tau(s)\).
Some position of \(x_*\) has bit \(P_\varphi\).
\item Every \(a^\natural_H\)-step projects under \(\tau\) to an
\(a\)-step in \(\mdl\). In particular, if \(P_{\icdia\rho\psi}(s)\)
is false, there is no frozen \(\rho\)-execution in \(\icbase(H)\)
from \(s\) to a position with bit \(P_\psi\).
\item If \(P_{\icdia\rho\psi}(s)\) is true, there is a frozen
\(\rho\)-execution in \(\icbase(H[\infty])\) from \emph{every}
\((s,g)\) to a position with bit \(P_\psi\).
\end{enumerate}
\end{lemma}

\begin{proof}
We first describe an individual execution, then assemble all the
executions needed by the finite model.

\smallhead{Witnesses with a distinguished bag}
For any true frozen execution from \(v\) to \(v'\) in \(\mdl\),
build a finite directed witness with two distinguished vertices, its
source and target, and a map to \(\mdl\) taking them to \(v,v'\).
Record atomic actions on edges and required test bits at vertices.
For an atom use a single edge with two formal endpoints, even if the
edge in \(\mdl\) is a loop. For a converse atom record the edge
in the opposite direction. A test uses one vertex serving as both
endpoints. Take one successful summand for a union. For composition,
choose an actual intermediate world and identify the first target
with the second source in disjoint copies of the witnesses. For
intersection, identify the two sources and the two targets. For star,
take a finite witnessing sequence and use composition, with a single
vertex for the empty sequence. Every identification is between
vertices with the same image in \(\mdl\).

By this construction, any assignment of the vertices to worlds of
a position structure that respects the atomic edges and all required
bits realizes the execution between the assigned endpoints. This
assertion follows by induction, since any subsequent identifications
still give assignments on both constituent witnesses.

Each witness has a tree decomposition with bags of size at most three
and a distinguished bag containing both endpoints. Here a decomposition
covers all vertices and edges, and the bags containing any one vertex
induce a connected nonempty subtree. For an atom or test use one bag.
A union inherits the chosen decomposition. For composition attach the
two distinguished bags to a new bag containing the source, intermediate
vertex and target. For intersection attach them to a new bag of the
two common endpoints. If one operand has coincident endpoints, the
other operand's endpoints may now have to be identified. Their two
occurrence subtrees meet at its distinguished bag, so their union is
connected. The new bag connects occurrences across the operands.
This proves the assertion, including finite iteration.

\smallhead{The base graph}
For each world \(v\) and each diamond occurrence true there, choose
a successful execution ending at a world satisfying the postcondition.
Use a separate copy of its witness decomposition. Tests merely record
bits, so these are finitely many finite trees.

Create a centre bag \(c_v\) for each \(v\), assigning all three
positions the value \(\tau=v\). Designate its first position as the
centre position. Take \(c_{v_*}\) as root. For every decomposition bag
\(B\), place its vertices injectively in \(I\), using a map
\(\iota_B\). Assign each occupied position the value of the witness
vertex in \(\mdl\), and fill every unused position with an arbitrary
value in \(W^{\mdl}\). For adjacent decomposition bags choose either
orientation \(B\to B'\) and put in a \emph{single} edge \(e\) with
\[
     J_e=\{(\iota_B(u),\iota_{B'}(u)):u\in B\cap B'\}.
\]
Record every witness edge \(u\xrightarrow a v\) in some bag containing
both vertices by setting the corresponding \(A^a_{ij}\). Start with
all action bits false and set only the specified bits.
Figure~\ref{fig:bags} illustrates the role of a single edge carrying
several pairs.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  dot/.style={circle,draw=ink,fill=white,inner sep=1pt,
              minimum size=5.7mm,font=\small},
  move/.style={->,draw=ink,semithick},
  pair/.style={draw=accent,densely dashed,semithick},
  bag/.style={rounded corners=5pt,draw=ink!50,fill=ink!3},
  every label/.style={font=\small}]
  \node[dot] (u) at (0,0) {\(u\)};
  \node[dot] (z) at (1.65,1.55) {\(z\)};
  \node[dot] (v) at (3.30,0) {\(v\)};
  \draw[move] (u) -- node[above left] {\(a\)} (z);
  \draw[move] (z) -- node[above right] {\(b\)} (v);
  \draw[move] (u) -- node[above] {\(c\)} (v);
  \draw[bag] (5.10,1.02) rectangle (9.92,2.04);
  \draw[bag] (5.10,-.56) rectangle (9.92,.46);
  \node[dot] (u1) at (5.65,1.53) {\(u\)};
  \node[dot] (z1) at (7.51,1.53) {\(z\)};
  \node[dot] (v1) at (9.37,1.53) {\(v\)};
  \node[dot] (u2) at (5.65,-.05) {\(u\)};
  \node[dot] (v2) at (9.37,-.05) {\(v\)};
  \draw[move] (u1) -- node[above] {\(a\)} (z1);
  \draw[move] (z1) -- node[above] {\(b\)} (v1);
  \draw[move] (u2) -- node[above] {\(c\)} (v2);
  \draw[pair] (u1) -- (u2);
  \draw[pair] (v1) -- (v2);
  \node[font=\footnotesize,text=accent] at (7.51,.74) {\(e\) carries both pairs};
  \node[font=\small] at (1.65,-1.02) {(a) A witness};
  \node[font=\small] at (7.51,-1.02) {(b) Two bags};
\end{tikzpicture}
\caption{A witness for \((a\icseq b)\cap c\). The dashed lines indicate pairs that lift together. With the upper copies of \(u,v\) as representatives,
the lower record realizes \(c\) by traversing \(e\), using the record,
and traversing the same edge backwards. Unused positions are omitted.}
\label{fig:bags}
\end{figure}

Finally, for every position \((x,i)\) with \(\tau(x,i)=v\), add
an edge from \(x\) to \(c_v\) carrying \(\{(i,1)\}\).
At the centre position itself the empty walk suffices. These contacts
include the source in the distinguished bag of every witness. Copy
all formula bits from \(\mdl\) according to \(\tau\).

Every \(D_H\)-step preserves \(\tau\), so the same holds for \(C_H\).
Each record for \(A_{a,H}\) is a genuine \(a\)-step under \(\tau\).
Equation~\eqref{eq:action} and preservation for frozen programs prove
(i) and (ii).

\smallhead{Starting at an arbitrary copy}
Fix \((s,g)\) of type \(v=\tau(s)\) and a diamond true at \(v\).
Follow the contact to a copy of the centre of \(v\), then go backwards
along the contact from the source in the distinguished witness bag
for this diamond. These moves locate a copy of that bag. They do
not constitute a prefix of the program execution.

Lift the decomposition tree from that copy, one parent--child
edge at a time. There is no competing choice of a parent. All
positions shared by adjacent bags are linked by the same lifted edge.
Connectedness of the occurrence subtree of a vertex now puts all its
occurrences in one \(C_{H[\infty]}\)-class. Choose one representative
of each witness vertex, using the original position \((s,g)\) as the
representative of the source. The centre contacts put it in precisely
the required class. A target identified with the source uses that very
representative.

Each recorded action can be executed by moving within \(C_{H[\infty]}\)
to its record, taking the recorded step and moving within
\(C_{H[\infty]}\) to the next representative. Tests hold at the
representatives themselves, since contacts preserve the original world.
The assignment property of the witness gives the required execution.
This proves (iii).
\end{proof}

The construction uses finiteness of the original model to prepare a
finite list of witnesses. A graph supplied in the reverse direction
will need no identifiable centres, decomposition trees or consistent
assignment of types along contacts.

\section{Walking machines and exact intersection}\label{sec:walk}

We next describe finite machines whose control is fixed by the input
program, independently of \(H\). The construction of intersection uses
a return computation related to the classical reduction of words in
free groups \cite{Benois}. Here the generators are not known when the
machine is constructed. All tests for cancellation must therefore be
expressible at a single bag of a prospective graph.

\subsection{Interfaces and regular operations}

A machine \(B\) has a finite control set \(Q\) and designated states
\(\icPos_i,\icOut_i\) for \(i\in I\). Its head is at a bag. Position
numbers are handled in the control. For each ordered pair \(p,q\)
there are three guards, any of which may be identically false.
\begin{itemize}
\item A stationary guard \(t_{pq}\) tests bits of the present bag and
previously defined unary predicates. On success the control changes
from \(p\) to \(q\) without moving.
\item A moving guard \(g_{pq}^{\sigma}\), with \(\sigma\in\{+,-\}\),
tests bits of one edge. It moves along that edge in direction
\(\sigma\), changing the control from \(p\) to \(q\).
\end{itemize}
The opposite direction is written \(-\sigma\).
Tests at the ends of a moving step can be made by separate stationary
steps. A stationary step with guard \(\top\) is called a silent step.
Unary predicates are evaluated on \(H\) and pulled back to its lifts.

After a graph and its bits have been fixed, the configuration graph has
vertices \((x,p)\in V\times Q\). It has one arc for every enabled
transition instance, with label \(1\), \(e\), or \(e\icinv\) as appropriate.
For a finite path \(\gamma\) in this graph let \(\lambda(\gamma)\in F\)
be its label product, using \(1\) for an empty path. Put
\begin{equation}\label{eq:WB}
 (W_B)_{(x,i),(y,j)}
  =\{\lambda(\gamma):(x,\icPos_i)
          \xrightarrow{\gamma}(y,\icOut_j)\}.
\end{equation}
By unique lifting, these are exactly the displacements of accepting
runs from group coordinate \(1\) in \(H[\infty]\). An entry is
nonempty precisely when the corresponding configuration reachability
holds on the finite base graph.

The machine for \(D\) moves forwards from \(\icPos_i\) to \(\icOut_j\)
on the bit \((i,j)\in J_e\). For \(D\icinv\) it moves backwards on
\((j,i)\in J_e\). For \(A_a\) it takes a stationary step on \(A^a_{ij}\),
and for \(A_a\icinv\) on \(A^a_{ji}\). A bit test \(P_\eta?\) uses a
stationary step on \(P_{\eta,i}\) with \(j=i\).

In each construction take disjoint control copies and fresh external
interfaces. All interface links below are silent. For union branch from
an entrance to the corresponding entrance of either operand and link
their exits to the corresponding new exits. For composition link exit
\(j\) of the first to entrance \(j\) of the second, with the other
interfaces linked to the outside. For converse reverse every transition
and exchange entrances and exits, keeping stationary guards and changing
the directions of moving guards. For star use three additional states
\(d_i\). Enter \(d_i\) from the new entrance \(i\), and allow \(d_i\) to
go to the new exit \(i\) or the old entrance \(i\). Link each old
exit \(j\) back to \(d_j\).

The resulting matrices are, respectively, the union, product, converse
and star of the operand matrices. Indeed, split paths at the new links,
or reverse a whole path in the converse case. Conversely, given
constituent paths, join them with those links. This works even if a
constituent machine has internal transitions back into its entrances
or out of its exits. A visit to such an interface cuts the run only
when the new link is taken.

\subsection{Return predicates}

For a guard \(b\) on edge records write
\(\icdia{\sigma:b}Z\) at \(x\) if some edge traversable from \(x\)
in direction \(\sigma\) satisfies \(b\) and leads to a bag satisfying
\(Z\). Write \([\sigma:b]Z\) for its universal dual.
For a fixed machine use one unary predicate \(L_{pq}\) per pair of
states. Take the simultaneous least solution of
\begin{equation}\label{eq:return}
\begin{aligned}
 L_{pq}={}&[p=q]\ \lor\ t_{pq}\
       \lor\bigvee_{u\in Q}(L_{pu}\land L_{uq})\\
 &{}\lor\bigvee_{\sigma\in\{+,-\}}\ \bigvee_{u,v\in Q}
       \icdia{\sigma:g^\sigma_{pu}\land g^{-\sigma}_{vq}}L_{uv}.
\end{aligned}
\end{equation}
Here \([p=q]\) is a Boolean constant. In the last clause the two
guards are checked on \emph{one} edge record.

\begin{lemma}[Returns]\label{lem:return}
\(L_{pq}(x)\) holds if and only if a run of \(B\) can start at
\((x,g)\) in state \(p\) and end at the same lifted bag in state \(q\)
in \(H[\infty]\), for one, equivalently every, \(g\in F\).
\end{lemma}
\begin{proof}
Iterate \eqref{eq:return} from the empty vector. An entry added in an
iteration gives an empty run, a stationary step, a concatenation, or
an excursion along a chosen edge followed by a return at its other end
and a traversal of that very edge in reverse. In the last case the guard
of the reverse step was already checked on the outward edge.
Induction on the iteration gives a run in each case.

Conversely, induct on the length of a returning run in the free lift.
An empty run or an initial stationary step is handled by the first
three clauses. Otherwise consider the first return to the initial
bag after the first move. By \iclem{lem:forest} it crosses the first
edge in reverse. The intervening segment returns to the neighbouring
lifted bag and the remaining suffix returns to the initial one.
Both are shorter. The last clause followed by concatenation applies.
Independence of \(g\) follows by left translation.
\end{proof}

For example, if \(e,f:x\to y\) are distinct parallel edges, a run
using \(e\) outwards and \(f\icinv\) back has displacement
\(ef\icinv\ne1\). Testing the two guards on independently chosen
edges could declare this run a return.

\subsection{Synchronizing two machines}

Compute \eqref{eq:return} on each operand, then allow extra stationary
steps \(p\to q\) guarded by the corresponding \(L_{pq}\).
Take pairs of states. Pair the two entrances of index \(i\) at the
new entrance \(i\), and likewise at each exit. Allow either machine
to take a stationary step alone. A moving step from \((p,r)\) to
\((q,s)\) in direction \(\sigma\) uses the conjunction
\[
                    g^{1,\sigma}_{pq}\land g^{2,\sigma}_{rs}
\]
on the same edge record. The two controls need not encode the same
position number during the run.

\begin{lemma}[Synchronization]\label{lem:sync}
The product \(B\) just described satisfies
\(W_B=W_{B_1}\cap W_{B_2}\).
\end{lemma}
\begin{proof}
Project a product run to either coordinate, omitting stationary steps
taken only by the other coordinate. Expand every return test of the
chosen coordinate by \iclem{lem:return}. All inserted runs have
displacement \(1\). This produces two accepting runs with the same
displacement and the prescribed entrance and exit indices.

Conversely, take a common displacement \(h\) in a fixed entry and lift
both runs from group coordinate \(1\). Ignoring stationary steps, reduce
each word by successively cancelling adjacent inverse letters. The
surviving letters in order are the unique reduced word \(d_1\cdots d_r\)
for \(h\). No cancelled pair can straddle a surviving letter, since
the two members would never become adjacent. Thus each original run
has the form
\[
              \gamma_0\,d_1\,\gamma_1\,d_2\cdots d_r\,\gamma_r
\]
where every \(\gamma_j\) returns to its starting lifted bag.
Indeed, cancelling an adjacent inverse pair deletes an immediate
reversal of an actual edge. The two runs can now take their return
segments separately using the stationary tests, and synchronize the
surviving moves. Each surviving letter specifies both the actual
edge and its direction. If \(r=0\) only the two return segments
are needed.
\end{proof}

Recursive assembly with this intersection construction produces the
\emph{positive machine} \(B^+_\rho\). The return equations for an
operand are computed before its extra return steps are used in a
product. Thus they refer to a completed machine, even if the operand
contains a star of an intersection. The basic steps,
\iclem{lem:matrix} and \iclem{lem:sync} give by induction
\begin{equation}\label{eq:positive}
                      W_{B^+_\rho}=R_\rho[\infty].
\end{equation}

A second least fixed point will be used to check acceptance. Given
terminal conditions \(D_p\) on the bags, take
\begin{equation}\label{eq:reach}
 Z_p=D_p\lor\bigvee_q(t_{pq}\land Z_q)
        \lor\bigvee_{\sigma,q}\icdia{\sigma:g^\sigma_{pq}}Z_q .
\end{equation}
Iteration from the empty vector gives at stage \(r+1\) exactly the
configurations with a path of length at most \(r\) to a terminal
configuration. This follows by splitting off the first step.

\section{Controlling coincidences in finite quotients}\label{sec:reverse}

Projection preserves positive witnesses. The converse of this assertion
fails dramatically. For a single moving loop \(a\) on a one-bag graph,
the displacements of \(a\icseq a^*\) in the free lift are the strictly
positive powers of \(a\). In every finite quotient they include the
identity. In contrast, distinct single generators \(a,b\) coincide in
the trivial quotient but can be separated in a finer quotient. The
prohibition machine must distinguish these two phenomena.

\subsection{Separation at a prescribed quotient}

Let \(\clF\) be the class of finite unions of sets of the form
\begin{equation}\label{eq:products}
                  d_0K_1d_1\cdots K_rd_r ,
          \qquad d_i\in F,\quad K_i\le F\text{ finitely generated}.
\end{equation}
We allow the empty union and \(r=0\). The use of such products is
related to the approach of Pin and Reutenauer \cite{PR} to profinite
closure of rational sets. We require only the following theorem.

\begin{theorem}[Ribes--Zalesskii {\cite{RZ}}]\label{thm:RZ}
A product of finitely many finitely generated subgroups of a free
group is closed in the profinite topology.
\end{theorem}

Equivalently, if \(g\notin K_1\cdots K_r\), some finite quotient
separates \(\pi_N(g)\) from \(\pi_N(K_1)\cdots\pi_N(K_r)\).
Indeed, cosets \(gN\) form a neighbourhood basis at \(g\).
We record the consequences needed below.

\begin{lemma}\label{lem:class}
The class \(\clF\) is closed under finite unions, products, inversion,
translations and intersection with a coset of a kernel.
If \(U\in\clF\) and \(g\notin U\), there is a kernel \(N\)
with \(\pi_N(g)\notin\pi_N(U)\).
\end{lemma}
\begin{proof}
For the first four operations expand the finite unions and multiply
adjacent constants, reversing the order of the factors for inversion.
Writing \(h_i=d_0\cdots d_i\), a set in \eqref{eq:products} equals
\[
 (h_0K_1h_0\icinv)(h_1K_2h_1\icinv)\cdots
             (h_{r-1}K_rh_{r-1}\icinv)h_r.
\]
Conjugation preserves finite generation. Translate by \(h_r\icinv\)
and apply \icthm{thm:RZ}, using the trivial subgroup for singletons.
Intersect the finitely many separating kernels to handle a finite union.

For a coset of \(N\), split each \(K_i\) into finitely many cosets
of \(K_i\cap N\). This subgroup is finitely generated since it has
finite index in \(K_i\). Explicitly, for right coset representatives
\(t\), with \(1\) representing the identity coset, and a finite
symmetric generating set of letters \(a\) for \(K_i\), use the elements
\(ta\,r(ta)\icinv\), where \(r(z)\) represents the coset of \(z\).
Multiplying the factors for successive prefixes of a word in the
subgroup telescopes to that word. After the splitting, each choice
of coset representatives in \eqref{eq:products} gives a product with
a fixed value modulo \(N\). Keep just the choices giving the required
coset.
\end{proof}

\begin{lemma}[Intersection at finite precision]\label{lem:precision}
For \(U,V\in\clF\) and a specified kernel \(N\), there is a kernel
\(P\le N\) such that for all \(P'\le P\),
\begin{equation}\label{eq:precision}
       \icproj{P'}{N}\bigl(\pi_{P'}U\cap\pi_{P'}V\bigr)
                         =\pi_N(U\cap V).
\end{equation}
\end{lemma}
\begin{proof}
For each coset \(c\) of \(N\) disjoint from \(U\cap V\), we have
\[
                 1\notin (U\cap c)(V\cap c)\icinv .
\]
The set on the right belongs to \(\clF\) by \iclem{lem:class}. Choose
a kernel \(P_c\) separating it from \(1\). Intersect \(N\) and these
finitely many kernels to obtain \(P\). If \(u\in U\) and \(v\in V\)
agree modulo \(P'\le P\), they lie in a common \(N\)-coset \(c\).
If it were one of the cosets just excluded, then
\(uv\icinv\in P'\subseteq P_c\) would contradict the separation.
Thus \(c\) contains some element of \(U\cap V\). This proves inclusion
from left to right. A common element gives the other inclusion.
\end{proof}

The common element obtained here can differ from \(u\) and \(v\)
modulo \(P'\). Only its image in the \emph{prescribed} quotient is
needed. We will arrange that both operands belong to \(\clF\) at
each intersection. No closure of \(\clF\) under arbitrary binary
intersection is needed.

\subsection{Adding reverse transitions}

Fix a machine and evaluate its guards on a finite base graph.
Mark some enabled arcs of its configuration graph. Keep all original
arcs and add, for each marked arc \(u\xrightarrow d v\), the arc
\(v\xrightarrow{d\icinv}u\), including when \(d=1\). This is a single
operation on the original arcs of this stage.
Write \(A\) for all arcs of the augmented graph and \(U\) for the
unmarked original arcs. Call the marking \emph{admissible} if
\begin{equation}\label{eq:admissible}
   \text{no directed closed walk in \(A\) contains an arc of \(U\).}
\end{equation}
Membership in \(U\) is kept separately even when an added reverse arc
has the same endpoints and label.

There is always an admissible choice. The \emph{exact marking} marks
precisely the original arcs whose endpoints lie in the same strongly
connected component of the original configuration graph. Every added
arc then has an original return path with the same endpoints. Replacing
added arcs by such paths shows that reachability of configurations is
unchanged. In particular no unmarked arc lies on a closed walk.

For a general marking the test must use the augmented graph. For
example, mark \(x\to y\) and \(y\to z\), leaving \(x\to z\)
unmarked. The original graph is acyclic, but the augmented graph has
the closed walk \(x\to z\to y\to x\).

\begin{lemma}\label{lem:component}
Under an admissible marking the set of labels of finite paths between
any two configurations of the augmented graph belongs to \(\clF\).
\end{lemma}
\begin{proof}
Every original arc internal to a strongly connected component of the
augmented graph lies on a closed walk. It must be marked, so it has
an actual reverse with inverse label. Every added arc has its original
arc as reverse. Hence every internal path can be retraced with inverse
label.

Fix a component, a configuration \(o\) in it, and a path from \(o\)
to each configuration \(v\) in it, of label \(h_v\), with \(h_o=1\).
The labels of closed walks at \(o\) form a subgroup \(K\). It is
generated by the finite set
\[
                 \{h_u d h_v\icinv:u\xrightarrow d v
                          \text{ internal to the component}\}.
\]
Each generator is realized by a closed walk, and the product of the
generators along any closed walk at \(o\) telescopes to its label.
The set of labels from \(u\) to \(v\) inside the component is exactly
\(h_u\icinv K h_v\). To see both inclusions, close a given path by
the chosen paths from \(o\) and back to \(o\), or retrace the path
to \(u\), follow a closed walk at \(o\), and then go to \(v\).

The condensation graph is finite and acyclic. Fixing the sequence
of components and the actual arcs between them gives a product of
internal label sets interspersed with fixed labels. There are only
finitely many choices. Their union has the required form.
\end{proof}

\subsection{A second machine at every program occurrence}\label{sec:minus}

Work from the leaves of an expanded program upwards. First build
\(B^0_\rho\) by the operations of \icsect{sec:walk}, using the already
augmented machines \(B^-_\alpha\) for the operands. In particular, at
an intersection compute the returns of these augmented operands before
forming the product. At a leaf start with the corresponding basic
machine. Then take a fresh marking of \(B^0_\rho\) and add its reverse
steps, obtaining \(B^-_\rho\). We require \eqref{eq:admissible} at every
stage. Each occurrence has its own marking. When a completed
submachine is used in a larger machine, its previously added arcs are
part of the input to the new stage. All earlier equations and checks
keep their original meanings.

Put \(U_\rho=W_{B^0_\rho}\) and \(S_\rho=W_{B^-_\rho}\). The first
symbol is a displacement matrix, distinct from the set \(U\) of
unmarked arcs at a stage. The constructions give
\begin{equation}\label{eq:assemble}
\begin{aligned}
 U_\delta&=R_\delta[\infty] &&(\delta\text{ basic}),\\
 U_{\alpha\cup\beta}&=S_\alpha\cup S_\beta,&
 U_{\alpha\icseq\beta}&=S_\alpha S_\beta,\\
 U_{\alpha\icinv}&=S_\alpha^\smile,&
 U_{\alpha^*}&=S_\alpha^*,\\
 U_{\alpha\cap\beta}&=S_\alpha\cap S_\beta,&
 U_\rho&\subseteq S_\rho .
\end{aligned}
\end{equation}
By \iclem{lem:component} all entries of \(S_\rho\) belong to \(\clF\).
In particular, after an intersection has been computed exactly on the
two input matrices, the new augmentation supplies the hypothesis for
the next use of \iclem{lem:precision}.

\subsection{Specifying the marking before the graph is known}\label{sec:bits}

The preceding construction can be specified by finitely many bits
indexed by the syntax. Let \(t_{pq},g^\sigma_{pq}\) be the guards of
\(B^0_\rho\), omitting the stage index. Introduce a bag bit \(b^0_{pq}\)
and two edge bits \(b^\sigma_{pq}\) for each ordered control pair.
The guards \(T,G\) for all augmented steps and \(u^0,u^\sigma\)
for the unmarked original steps are
\begin{equation}\label{eq:guards}
\begin{aligned}
 T_{pq}&=t_{pq}\lor(t_{qp}\land b^0_{qp}),&
 u^0_{pq}&=t_{pq}\land\neg b^0_{pq},\\
 G^\sigma_{pq}&=g^\sigma_{pq}\lor
       (g^{-\sigma}_{qp}\land b^{-\sigma}_{qp}),&
 u^\sigma_{pq}&=g^\sigma_{pq}\land\neg b^\sigma_{pq}.
\end{aligned}
\end{equation}
Both moving guards on the right of the same expression are read on
the very same edge. A bit on a disabled arc has no effect.

It suffices to disjoin all alternatives for one control pair and
direction before marking. At any fixed bag or edge, all enabled
alternatives then have the same endpoints in the configuration graph
and the same label in \(F\). The exact marking is constant on these
alternatives. Conversely, a bit on the disjunction can be assigned to
every enabled alternative without changing either the augmented steps
or the unmarked steps. Distinct actual edges retain separate bits.

Given a base graph, assign exact markings from the leaves upwards.
Later bits are never read by an earlier machine. Conversely, given a
fully labelled candidate graph, take the actual edges of this final
graph as the free generators \emph{at every stage}. Even two edges
indistinguishable by an earlier guard retain their own identities
when taking returns and forming products.

\section{A common finite quotient}\label{sec:common}

The two directions of the graph criterion use different properties of
the markings. For a graph that we construct from a model, we can
choose the exact marking. For a graph returned by the decision
procedure, we know only admissibility. We first treat the latter case.

\subsection{Refinement for arbitrary admissible markings}

\begin{theorem}[Common precision]\label{thm:common}
Fix a finite base graph with admissible markings at all stages.
For every program \(\rho\) and every kernel \(N\) there is a kernel
\(M\le N\) such that, for every \(M'\le M\),
\begin{equation}\label{eq:common}
             \icproj{M'}{N}R_\rho[M']\subseteq\pi_N S_\rho .
\end{equation}
The inclusion holds simultaneously for all base position pairs.
\end{theorem}

\begin{proof}
It suffices to prove the inclusion for \(M\) itself.
Equation~\eqref{eq:mon} then gives it for every finer kernel. We
induct on the expanded program, with the target \(N\) universally
quantified in the induction hypothesis.

For a basic step \(\delta\) we have
\(R_\delta[N]=\pi_N U_\delta\). Indeed the nonempty entries for a
stationary step consist of \(1\), and the moving entries consist of
the images of the corresponding generators or inverses. Take \(M=N\).

For union and composition use the same target \(N\) for both operands
and intersect their two resulting kernels. Both operand inclusions
hold at this common \(M\). Direct images commute with union, giving
the claimed inclusion by \eqref{eq:assemble}. For composition the
calculation is
\begin{align*}
 \icproj{M}{N}R_{\alpha\icseq\beta}[M]
    &=(\icproj{M}{N}R_\alpha[M])(\icproj{M}{N}R_\beta[M])\\
    &\subseteq (\pi_NS_\alpha)(\pi_NS_\beta)
       =\pi_N U_{\alpha\icseq\beta}
       \subseteq\pi_N S_{\alpha\icseq\beta}.
\end{align*}
The intermediate position can be any element of \(X\), because
the operand hypotheses hold for all entries simultaneously.
For converse, transpose and invert the operand inclusion and use
\eqref{eq:assemble}.

For \(\alpha^*\) take the single kernel \(M\) obtained for \(\alpha\)
at precision \(N\). By \iclem{lem:matrix},
\begin{align*}
 \icproj{M}{N}R_{\alpha^*}[M]
 &=\bigcup_{r\ge0}\bigl(\icproj{M}{N}R_\alpha[M]\bigr)^r\\
 &\subseteq\bigcup_{r\ge0}(\pi_N S_\alpha)^r
    =\pi_N U_{\alpha^*}\subseteq\pi_N S_{\alpha^*}.
\end{align*}
Each matrix product represents genuinely composable executions by
\eqref{eq:translate}. The operand inclusion covers every one-step
displacement, so the choice of \(M\) is independent of \(r\).

Now let \(\rho=\alpha\cap\beta\). For each \(s,t\in X\), apply
\iclem{lem:precision} to \((S_\alpha)_{st},(S_\beta)_{st}\) and \(N\).
The hypotheses hold by \iclem{lem:component}. Intersect the resulting
finitely many kernels, obtaining a single \(P\le N\) with
\begin{equation}\label{eq:P}
          \icproj{P}{N}(\pi_P S_\alpha\cap \pi_P S_\beta)
                       =\pi_N(S_\alpha\cap S_\beta).
\end{equation}
Use \emph{\(P\) as the target} in the two induction hypotheses,
and intersect the resulting kernels to get \(M\le P\).
We have
\begin{align}
 \icproj{M}{N}R_\rho[M]
 &=\icproj{P}{N}\icproj{M}{P}(R_\alpha[M]\cap R_\beta[M])
       \nonumber\\
 &\subseteq\icproj{P}{N}\bigl(\icproj{M}{P}R_\alpha[M]
                        \cap\icproj{M}{P}R_\beta[M]\bigr)
       \nonumber\\
 &\subseteq\icproj{P}{N}\bigl(\pi_P S_\alpha\cap\pi_P S_\beta\bigr)
       \nonumber\\
 &=\pi_N(S_\alpha\cap S_\beta)
    =\pi_N U_\rho\subseteq\pi_N S_\rho .\label{eq:meet-step}
\end{align}
The first inclusion is \eqref{eq:image}. The second uses the two
operand hypotheses with target \(P\), the next equality is
\eqref{eq:P}, and the equality with \(\pi_N U_\rho\) follows from
synchronization. This completes the induction.
\end{proof}

The order of choices in \eqref{eq:meet-step} is important. For example,
in \(((\alpha\cap\beta)^*\icseq\gamma)\cap\delta\) the outer intersection
chooses an intermediate precision \(P\) using its two completed operand
machines. This target passes through the composition and star to the
inner intersection. The latter may choose a still finer target for
\(\alpha,\beta\). All the matrices used to select those precisions were
defined on the same base graph before any quotient was chosen.

\begin{corollary}\label{cor:common}
Let \(\mathcal D\) be a finite list of triples \((\rho,s,t)\)
with \((S_\rho)_{st}=\varnothing\). There is a single kernel \(M\)
for which \((R_\rho[M])_{st}=\varnothing\) for all the triples.
\end{corollary}
\begin{proof}
Apply \icthm{thm:common} with \(N=F\), the kernel of the trivial
quotient, and intersect the resulting finitely many kernels.
Use \(M=F\) for an empty list. A nonempty set has nonempty image
even in the trivial group.
\end{proof}

\subsection{Exact markings in every finite quotient}

\begin{lemma}[Replacing an added reverse step]\label{lem:replace}
If every marking is exact, then for every kernel \(L\)
and every program \(\rho\),
\begin{equation}\label{eq:exact}
              \pi_L S_\rho=\pi_L U_\rho\subseteq R_\rho[L].
\end{equation}
\end{lemma}
\begin{proof}
At one stage consider a marked original arc \(u\xrightarrow d v\).
Choose an original path from \(v\) to \(u\) with label \(b\).
Let \(m\ge1\) be the order of \(\pi_L(db)\) in \(F/L\).
Starting at \(v\), take that return path, then repeat the arc and
the return path \(m-1\) times. This original path ends at \(u\) and
has label \(b(db)^{m-1}\). Since
\[
                  \pi_L(d)\,\pi_L\bigl(b(db)^{m-1}\bigr)
                          =\pi_L((db)^m)=1 ,
\]
it reads precisely the image of \(d\icinv\). The order of the factors
also works in a noncommutative quotient. Replace every reverse step
added at this stage in a finite accepting path. Each replacement uses
only original arcs of this stage, preserves both configurations, and
preserves the quotient displacement. All earlier return guards have
fixed values on these configurations. This proves equality of the two
images in \eqref{eq:exact}, since all original arcs were retained.

For the inclusion induct on the program. Basic steps project exactly.
For regular operations and converse use \iclem{lem:matrix} and
monotonicity. At an intersection use
\[
 \pi_L U_{\alpha\cap\beta}
   =\pi_L(S_\alpha\cap S_\beta)
   \subseteq\pi_L S_\alpha\cap\pi_L S_\beta
   \subseteq R_\alpha[L]\cap R_\beta[L]
   =R_{\alpha\cap\beta}[L].
 \qedhere
\]
\end{proof}

In particular \((S_\rho)_{st}\ne\varnothing\) implies a true
frozen execution from \(s\) to \(t\) on the base graph, by taking
\(L=F\). The exact image interpretation of this lemma is developed
in \appx{app:stable}.

\subsection{The finite graph criterion}\label{sec:criterion}

We now specify a property of a finite labelled graph with a starting
bag. An equation for an entire configuration graph can be expressed
by unary variables indexed by controls. In particular, for a set of
arcs \(D\) let \(\icPre_D Z\) be the vector of existential one-step
preimages. With the notation of \eqref{eq:guards} it is given, for
the augmented arcs, by
\[
 (\icPre_A Z)_p=\bigvee_q(T_{pq}\land Z_q)
               \lor\bigvee_{\sigma,q}\icdia{\sigma:G^\sigma_{pq}}Z_q .
\]
For \(\icPre_U\) replace the guards by \(u^0,u^\sigma\).
For each stage define the vector
\begin{equation}\label{eq:bad}
                  \icBad=\nu X'.\,\mu Y.\,
                         (\icPre_U X'\lor\icPre_A Y).
\end{equation}
Here \(\mu,\nu\) denote simultaneous least and greatest fixed points,
respectively. All the operators are monotone. At a fixed value of
\(X'\) the inner least fixed point permits a finite path of arbitrary
augmented steps, followed by one unmarked step into \(X'\).
The outer greatest fixed point comprises exactly the configurations
with a run using infinitely many unmarked steps. Indeed, one can
iterate the finite segments from a member of the greatest fixed point.
Conversely, the configurations admitting such a run form a
post-fixed point by splitting at the first unmarked step.
On a finite graph such a run exists somewhere precisely when a
closed walk contains an unmarked step. One direction follows by
repeating the walk. In the other direction some particular unmarked
arc recurs infinitely often. Thus \eqref{eq:admissible} is equivalent
to falsity of every component of \(\icBad\) everywhere.

For each occurrence \(\chi=\icdia{\rho}\psi\), use \eqref{eq:reach}
with terminal condition \(P_{\psi,j}\) at exit \(j\) and false
elsewhere. Write \(\icHit^\pm_{\rho,i,\psi}\) for its value at
entrance \(i\) of \(B^\pm_\rho\). For \(s=(x,i)\),
\begin{align}
 \icHit^+_{\rho,i,\psi}(x)
    &\iff \exists t\in X\
          (P_\psi(t)\land (R_\rho[\infty])_{st}\ne\varnothing),
     \label{eq:hitp}\\
 \icHit^-_{\rho,i,\psi}(x)
    &\iff \exists t\in X\
          (P_\psi(t)\land (S_\rho)_{st}\ne\varnothing).
     \label{eq:hitm}
\end{align}
These equivalences follow from \eqref{eq:WB} and \eqref{eq:positive}.
In particular both machines test the existence of a finite run.

Let \(\icBool\) be the conjunction of the Boolean truth tables at
all three positions. With \(\ell\) ranging over augmentation stages
and \(p\) over their controls put
\begin{align}
 \Gamma={}&\icBool\land\bigwedge_{\ell,p}\neg\icBad^\ell_p
     \nonumber\\
 &{}\land\bigwedge_{\chi=\icdia{\rho}\psi,\,i\in I}
   \bigl((P_{\chi,i}\to\icHit^+_{\rho,i,\psi})\land
    (\neg P_{\chi,i}\to\neg\icHit^-_{\rho,i,\psi})\bigr),
       \label{eq:local}\\
 \Theta_\varphi={}&
    \left(\bigvee_{i\in I}P_{\varphi,i}\right)
      \land\nu Z.\bigl(\Gamma\land[+:\top]Z\land[-:\top]Z\bigr).
      \label{eq:global}
\end{align}
The last fixed point requires \(\Gamma\) on the entire undirected
component of the starting bag, including neighbours across edges
with empty \(J_e\). We may discard all other components.
Indeed, this component is closed under every move in both directions,
so restricting to it commutes with iteration of each equation.

\begin{theorem}[Finite graph criterion]\label{thm:graph}
A formula \(\varphi\) has a finite model if and only if
\(\Theta_\varphi\) holds at the starting bag of some finite base graph.
\end{theorem}
\begin{proof}
Suppose first that there is a finite model. Take the graph from
\iclem{lem:witness} and assign exact markings from the leaves upwards.
The Boolean and root conditions hold, and all stages are admissible.
A true diamond gives a positive hit by part (iii) of that lemma
and \eqref{eq:hitp}. A negative-machine hit at a false diamond would,
by \eqref{eq:hitm} and \iclem{lem:replace} for \(L=F\), give a frozen
execution in the base graph to a true postcondition. This contradicts
part (ii) of \iclem{lem:witness}. Hence \eqref{eq:global} holds.

Conversely, restrict a finite witness of \eqref{eq:global} to the
component of the starting bag. All markings are admissible.
List all triples
\[
 (\rho,s,t)\quad\text{such that}\quad
     \chi=\icdia{\rho}\psi\text{ occurs in }\varphi,\quad
     \neg P_\chi(s),\quad P_\psi(t).
\]
The list is finite. By \eqref{eq:local} and \eqref{eq:hitm} every
listed entry of \(S_\rho\) is empty. Take the single kernel \(M\)
supplied by \iccor{cor:common}. If an execution were to run from
\((s,h)\) to \((t,k)\) for a listed triple, then
\(h\icinv k\in(R_\rho[M])_{st}\) by \eqref{eq:translate}, a contradiction.

For a true diamond at \(s\), \eqref{eq:hitp} gives a \(t\) with
\(P_\psi(t)\) and a displacement \(d\in(R_\rho[\infty])_{st}\).
By \eqref{eq:mon} and \eqref{eq:translate}, every \((s,h)\)
has an execution to \((t,h\pi_M(d))\). Thus \eqref{eq:truth}
holds at all positions of \(\icbase(H[M])\). The Boolean truth tables
also hold there by pullback. Apply \iclem{lem:freeze} to this nonempty
structure with \(3|V|[F:M]\) worlds. A copy of a starting position
carrying \(P_\varphi\) satisfies \(\varphi\).
\end{proof}

\section{An alternating automaton on finite graphs}\label{sec:auto}

The criterion \eqref{eq:global} consists of unary equations, but
naively eliminating all simultaneous fixed points and enumerating
all possible edge labels could make its explicit description much
larger. We compile the equations directly. In particular, bits will
be read locally on a graph over a fixed alphabet.

\subsection{The target model of computation}

We use the graph automata of Boja\'nczyk
\cite[Definitions 3, 7 and 8]{Boj}. An input is a vertex-labelled
directed graph with a distinguished vertex and a single edge relation.
A two-way alternating automaton has a finite state set
\(Q_{\icaut}=Q_\exists\mathbin{\dot\cup}Q_\forall\), an initial state,
a priority for each state and a transition function
\[
  \delta:Q_{\icaut}\times\Sigma\longrightarrow
               \mathcal P(\{0,+,-\}\times Q_{\icaut}).
\]
In the acceptance game the owner of the current state chooses an
allowed transition and a corresponding vertex. Direction \(0\)
stays in place, \(+\) takes an outgoing edge and \(-\) takes an
incoming edge. A player with no legal move loses. An infinite play
is won by the existential player if the least priority seen infinitely
often is even. Acceptance means that this player has a winning
strategy from the designated start.

\begin{theorem}[Boja\'nczyk {\cite[Corollary 17 and Theorem 18]{Boj}}]
\label{thm:Boj}
It is decidable in deterministic exponential time whether a given
two-way alternating parity automaton accepts some finite pointed graph.
\end{theorem}

We use only priorities \(1,2\), so the existential player wins an
infinite play exactly when priority \(1\) occurs only finitely often.

\subsection{A fixed alphabet}\label{sec:encode}

Take the alphabet \(\{\mathsf V,\mathsf E,\mathsf B,\mathsf T\}\)
for bags, edge records, auxiliary vertices and ends of chains.
Enumerate all bag and edge bits used in the construction as
\(1,\ldots,b\). Test bit \(i\) of a bag or edge record by \(D_i\), where
\[
      D_0=\icdia{+}\mathsf T,\qquad
      D_{i+1}=\icdia{+}(\mathsf B\land D_i).
\]
To encode an assigned bit vector, attach to its vertex, for each
true bit \(i\), a fresh outgoing chain through \(i\) vertices labelled
\(\mathsf B\) and then one vertex labelled \(\mathsf T\). Use disjoint
chain interiors and give their vertices no further edges. This reads
back exactly the assigned bits.

For an actual base edge \(e:x\to y\) create a record vertex \(z\)
labelled \(\mathsf E\) and use \(x\to z\to y\), attaching the bits
of \(e\) to \(z\). A guarded move and its dual become
\begin{align}
 \icdia{\sigma:g}Z
    &\longmapsto \icdia{\sigma}\bigl(\mathsf E\land g^\circ
                \land\icdia{\sigma}(\mathsf V\land Z)\bigr),
      \label{eq:move}\\
 {}[\sigma:g]Z
    &\longmapsto [\sigma]\bigl(\neg\mathsf E\lor\neg g^\circ
                \lor[\sigma](\neg\mathsf V\lor Z)\bigr).
      \label{eq:allmove}
\end{align}
The circuit \(g^\circ\) reads the bits at the current record.
Both moves use the indicated direction, including for converse.
The two guards in the last line of \eqref{eq:return} belong
to a single \(g^\circ\). Choosing the record precedes challenging
either guard.

\begin{lemma}\label{lem:decode}
The translation, with an additional initial test for \(\mathsf V\),
preserves existence of a finite pointed graph satisfying
\eqref{eq:global} in both directions.
\end{lemma}
\begin{proof}
For the constructed encoding, the chain tests recover the prescribed
bits and each record represents exactly its original edge.

Conversely take an arbitrary four-letter graph. Retain \(\mathsf V\)
vertices as bags and read all bits by the predicates \(D_i\).
For each directed two-step walk \(x\to z\to y\) of types
\(\mathsf V,\mathsf E,\mathsf V\) create one edge of identity
\((x,z,y)\) with the bits read at \(z\). A record with several
predecessors and successors contributes one edge for each pair.
Different records may yield parallel edges. For any valuation of
\(Z\) on bags, \eqref{eq:move} holds precisely on the existential
preimage for this decoded edge relation. The choice of the intermediate
vertex fixes the record, and the second step fixes the remaining
endpoint. The inverse case reverses both steps. The universal case
follows by duality, also when a record has no suitable endpoint.

Consequently the translated right-hand sides restricted to bags agree
with the original equation operators applied to the restricted
valuations. Recursive continuation variables are inspected only at
bags. Restriction therefore commutes with every approximation starting
at the empty or the full vector. This applies to an inner block with
the outer variables fixed, hence also to nested fixed points. Decode
all bits and edges before taking the starting component. No degree
requirement on a record or on a chain has been used.
\end{proof}

\subsection{Compiling the game}

Give a state to each Boolean gate, move and equation variable. At a
disjunction the existential player chooses a child by a stationary move.
At a conjunction the universal player does so. Existential and
universal modalities use the corresponding owner and direction.
A letter test has a transition determined by the input letter to a
true or false terminal state. The true terminal belongs to the
universal player and has no moves, and the false terminal belongs to
the existential player and has no moves. Negations are implemented by
dual gates, with at most a positive and a negative copy of any gate.

For the positive versions of \eqref{eq:return} and \eqref{eq:reach},
each unfolding of a variable passes through a state of priority \(1\).
The dual versions use priority \(2\). Ordinary gates have priority \(2\).
To verify a true least fixed point variable the existential player
can use its first stage of entry in the iteration from below. Each
challenge to a recursive variable in the same block can be met at a
strictly smaller stage. At a false variable the universal player can
instead keep a false challenge, leading either to a false terminal,
a losing subsidiary test, or infinite unfolding in this block.
The dual argument verifies the negative copies. In particular
these states check the actual least solution of the return equations.

For the last conjunct of \eqref{eq:global}, the universal player can
test the local condition or continue along any decoded edge in either
direction. An infinite play that just continues this traversal is won
by the existential player. The initial state also checks the starting
letter and the disjunction of root bits.

\smallhead{The check on augmented components}
We implement the negation of \eqref{eq:bad} directly. From any bag
the universal player may challenge any control \(p\) at any stage.
For each such stage use continuation states \(X_p\) of priority \(2\).
At \(X_p\) check the conjunction
\begin{equation}\label{eq:tick}
  \bigwedge_{p\xrightarrow{a}q\ \text{in }A}[a]X_q
  \quad\land\quad
  \bigwedge_{p\xrightarrow{u}q\ \text{in }U}
                        [u]\ictick(X_q).
\end{equation}
The indices here are guarded transition schemes, one per control
pair and direction. For a stationary guard \(t\), the box means
\(t\to X_q\), with the indicated continuation. For a moving guard
it means \eqref{eq:allmove}. The state \(\ictick(X_q)\) has priority
\(1\) and makes one stationary move to \(X_q\).
The first conjunction permits any augmented step. The second permits
an unmarked original step and records that choice, even if the same
step can also be taken under the first conjunction.

If \eqref{eq:admissible} holds, the existential player can refute
disabled guards or malformed moves and follow every legal challenge.
In a play remaining in this check, infinitely many ticks would give
an infinite legal run with infinitely many unmarked arcs, contrary to
\eqref{eq:admissible} on a finite graph. If a forbidden closed walk
exists, the universal player can start on it, repeat it, and choose the
second conjunction on an unmarked arc at each turn. A challenge to
the truth of an enabled guard loses for the existential player.
Continuing the play yields infinitely many ticks, also a loss.

\smallhead{Why two priorities suffice}
An operand return block is closed before use by its parent. A
reachability block and a check of \eqref{eq:tick} can invoke only
completed guards and earlier return blocks. Testing \(P_\theta\)
reads a bit and cannot re-enter the global check for \(\theta\).
There are no cycles among distinct blocks of the dependency graph.
Inside a block all circuits between unfoldings are acyclic.
An infinite play must therefore eventually stay in the global
traversal, in one recursive equation block, or in one check
\eqref{eq:tick}. Once it enters a subsidiary test it never resumes
its caller. The preceding local priority arguments thus give the
correct result for the whole game.

\begin{proposition}\label{prop:auto}
From \(\varphi\) one can construct a two-way alternating co-B\"uchi
automaton \(\icaut_\varphi\) over four letters such that
\[
  \varphi\text{ has a finite model}\quad\Longleftrightarrow\quad
  \icaut_\varphi\text{ accepts some finite pointed graph}.
\]
\end{proposition}
\begin{proof}
The game tests the four-letter translation of \eqref{eq:global}.
Apply \iclem{lem:decode} and \icthm{thm:graph}.
\end{proof}

\section{Size of the decision procedure}\label{sec:size}

We count controls first and then account for every transition guard
and every input wire to the equation blocks. Even a machine with few controls can have large guards.

\subsection{Width and the number of controls}

Cut the syntax tree at tests, counting each frozen test as a leaf of
the surrounding program. Count programs inside tests in their own
trees. The trees rooted at the immediate programs of all diamonds,
after the constant-size action expansion \eqref{eq:action}, have total
size \(O(n)\). They preserve the corresponding widths. For a subtree
of size \(m\) and width \(k\), let \(q\) count the controls at its root,
for either construction. For an absolute constant \(c\) we have
\[
\begin{array}{ll}
 q\le c &\text{at a leaf},\\
 q\le q_1+c &\text{for a unary operation},\\
 q\le q_1+q_2+c &\text{for union and composition},\\
 q\le q_1q_2+c &\text{for intersection}.
\end{array}
\]
Return predicates contribute guards, and augmentation contributes
transitions. Neither step requires additional controls in the machine.

\begin{lemma}\label{lem:count}
For \(C\ge c+2\) we have \(q\le f(m,k)=(1+Cm/k)^k\).
\end{lemma}
\begin{proof}
For fixed \(m\), extend \(k\) to positive real values. With
\(x=Cm/k\) the derivative of \(\log f\) with respect to \(k\) is
\(\log(1+x)-x/(1+x)\ge0\), as is seen by differentiating in \(x\).
Increasing \(m\) by one gains at least \(C\) for \(k\ge1\).
This deals with leaves and unary operations.

For union and composition increase both widths to their maximum \(k\).
The binomial expansion gives
\[
 f(m_1+m_2+1,k)\ \ge\ f(m_1,k)+f(m_2,k)+C-1.
\]
The constant terms lose one, the linear terms gain \(C\), and each
higher power gives a nonnegative difference. For intersection put
\(k=k_1+k_2\). The weighted arithmetic--geometric mean inequality with
weights \(k_i/k\) yields
\[
 (1+Cm_1/k_1)^{k_1}(1+Cm_2/k_2)^{k_2}
                  \le (1+C(m_1+m_2)/k)^k.
\]
The new syntax node pays for the interface controls. Induction gives
the claim.
\end{proof}

Let \(Q\) be the maximum of two and the control counts of all machines,
including those just before augmentation. Monotonicity in both
arguments gives an absolute \(C'\) with
\begin{equation}\label{eq:count}
                    Q\le(1+C'n/w)^w .
\end{equation}

\subsection{Explicit description length}

Store the three guards per ordered pair as Boolean circuits with
references to completed subcircuits and to separately represented
equation variables. At a product transition from \((p,r)\) to
\((q,s)\) each moving guard is one conjunction. The stationary
guard is
\[
 \bigl([r=s]\land(t^1_{pq}\lor L^1_{pq})\bigr)
 \ \lor\
 \bigl([p=q]\land(t^2_{rs}\lor L^2_{rs})\bigr),
\]
where \(L^1,L^2\) belong to the two operand blocks. In particular the
entire return computation is shared across the other coordinate.
For the regular operations we redirect references and add the
interface links. Formula~\eqref{eq:guards} uses a constant number of
new bits and gates per ordered pair. Thus the bag and edge vocabulary,
including the original formula, action and position bits, uses
\(b=O(nQ^2)\) bits. This counts the fields of a label independently
of the number of vertices of the unknown graph.

\begin{table}[tb]
\centering
\caption{Upper bounds per program occurrence, counting all wires.}
\label{tab:cost}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Construction & Entries & Gates and wires\\
\midrule
Guards before and after augmentation & \(O(Q^2)\) & \(O(Q^2)\)\\
Reachability in \eqref{eq:reach} & \(O(Q)\) & \(O(Q^2)\)\\
Concatenation in \eqref{eq:return} & \(O(Q^2)\) & \(O(Q^3)\)\\
Enclosing moves in \eqref{eq:return} & \(O(Q^2)\) & \(O(Q^4)\)\\
Universal checks in \eqref{eq:tick} & \(O(Q)\) & \(O(Q^2)\)\\
\bottomrule
\end{tabular}
\end{table}

For clarity, Table~\ref{tab:cost} separates the two costly terms of
the return operator. Concatenation enumerates \(p,q,u\). The enclosing
term enumerates \(p,q,u,v\) and one of two directions. For each choice
it refers to two old guards and one return variable. Each intersection
uses only a constant number of operand blocks. A diamond uses the
bit of its postcondition. Its evaluation is shared by all challenges
to that occurrence.

The bit tests \(D_i\) use \(O(b)\) gates in total by sharing the
chain suffixes. Each guarded move needs only constantly many additional
gates and wires in the four-letter translation. Taking duals at most
doubles the count. The result is \(O(nQ^4)\) gates and wires including
the global checks. We can enumerate them in polynomial time in
\(n,Q\), with logarithmic overhead per index in a binary description.
The automaton of \propn{prop:auto} therefore has explicit description
length polynomial in \(n,Q\).

\begin{proof}[Upper bounds in \icthm{thm:main} and \icthm{thm:quant}]
Apply \icthm{thm:Boj} to this description. From \eqref{eq:count} the
time bound is
\[
 2^{\operatorname{poly}(n,Q)}
       \ \le\ 2^{(1+n/w)^{O(w)}}\ \le\ 2^{2^{O(n)}} .
\]
Indeed \(1+n\le(1+n/w)^w\), and
\(w\log(1+n/w)\le n\) for natural logarithms. With \(w\) bounded,
\(Q\) is polynomial in \(n\). The algorithm asks only for a finite
graph accepted by the automaton. The size of the common group
quotient does not enter this running time.
\end{proof}

\begin{proof}[Upper bound in \iccor{cor:loop}]
Translate \(\icLP(\rho)\) as \(\icdia{\rho\cap\icone}\top\).
If a diagonal operation is given as a program, translate it as
the test of this formula. At each occurrence the argument is used
once. Every surrounding program counts each translated test as a
leaf. Thus the resulting intersection width is at most two. This linear translation preserves truth on each model.
\end{proof}

\section{The lower bound with flat intersections}\label{sec:lower}

We give the reduction explicitly for two reasons. It produces finite
trees on positive instances, and its addressing mechanism will be
replaced in \icsect{sec:linear} to obtain length-sensitive bounds.
Throughout both reductions there is just one action \(a\), used
forwards, and every test has a propositional argument.

\subsection{Alternating computations}

We use the alternation theorem of Chandra, Kozen and Stockmeyer
\cite[Theorems 3.3 and 3.4, Corollary 3.5]{CKS}. For the constructible
bounds \(S(s)\ge s+1\) used here, it gives
\begin{equation}\label{eq:CKS}
 \icAS(O(S(s)))=\bigcup_{c>0}\icDT(2^{cS(s)}).
\end{equation}
Here \(s\) is the input length. Fix a language on the right and an
alternating machine for it. All state sets, alphabets and rule tables
below are constant for the reduction. A nonhalting configuration has
a nonempty finite set of applicable rules. In an accepting tree an
existential configuration has one chosen child, a universal one has a
child for each applicable rule, and every leaf accepts.

We may require every branch to halt. There are fewer than
\(2^{cS(s)}\) configurations for a suitable constant \(c\).
Start with the accepting configurations and repeatedly add any
existential configuration with a successor already present, and any
universal configuration all of whose successors are present. At stage
\(i\) we have exactly the configurations admitting accepting trees of
height at most \(i\), by induction. The iteration stabilizes within the
configuration bound. A clock of \(O(S(s))\) bits rejecting on timeout
thus preserves acceptance. Simulate a fixed number of tracks, heads
and the clock on one tape. Deterministic scans gather the symbols and
perform the updates, with the original choice made once at the
corresponding branching state. These scans terminate and use only a
constant factor more space. Initialization, including setting up the
clock, is performed by the machine. Denote the resulting machine by
\(M\).

For an input word \(u\) of length \(s\), take \(B=2^m\) large enough
for the whole tape and at least one blank beyond the initial explicit
prefix. The machine uses a left boundary marker and never moves out of
this interval on a legal computation. A rule has the form
\(t:(q,\sigma)\mapsto(q',\tau,\delta)\), with
\(\delta\in\{-1,0,1\}\). The initial tape has a single head. We may include a deterministic
initial step, so the rule table is nonempty.

\subsection{Segments and local constraints}

A configuration is written along a path of \(B\) vertices, one per
cell. Every local requirement below is placed under \([a^*]\) at
the root. A field \(v\) ranging over a fixed finite set \(D_v\) is
represented by one proposition \((v=z)\) per \(z\in D_v\). Require
the disjunction of the values and forbid each pair of distinct values
simultaneously. The following abbreviations propagate values across a program \(R\).
\begin{align*}
 \operatorname{Copy}_R(v,w)
    &=\bigwedge_{z\in D_v}\bigl((v=z)\to [R](w=z)\bigr),\\
 \operatorname{Set}_R(v,\gamma)
    &=(\gamma\to[R]v)\land(\neg\gamma\to[R]\neg v).
\end{align*}
A missing target value denotes false. The second line is for a single
Boolean bit \(v\), with its value determined by the source formula
\(\gamma\).

\smallhead{Addresses}
Use low-order bit first, with address bits \(b_0,\ldots,b_{m-1}\)
and carry bits \(h_0,\ldots,h_m\). Require
\[
 h_0,\qquad h_{i+1}\leftrightarrow(h_i\land b_i),\qquad
 \operatorname{Set}_a(b_i,b_i\oplus h_i)\qquad(0\le i<m),
\]
where \(\oplus\) is exclusive disjunction. Put
\(\icLast=h_m\) and \(\icZero=\bigwedge_{i<m}\neg b_i\).
Require \(\icZero\) at the root and
\(\neg\icLast\to\icdia a\top\) globally. Since \(h_i\) says that every
lower bit is one, the address after any \(j\) steps from the root is
\(j\bmod B\). Every path prefix starting at address zero and staying within a
segment can be continued to address \(B-1\).

\smallhead{Contents}
Let \(\Gamma\) be the tape alphabet. The centre field \(c\) takes
values in \(\Gamma\cup(Q_M\times\Gamma)\), with the second kind
recording a head. Left and right fields \(\ell,r\) take the same
values or the outside symbol \(\#\). A field \(d\) records the control
state and scanned symbol for the segment. A field \(j\) records the
rule used to enter the segment or the initial marker \(\mathsf{init}\).
Require
\[
 (\ell=\#)\leftrightarrow\icZero,\qquad
 (r=\#)\leftrightarrow\icLast,\qquad
 (c=(q,\sigma))\to(d=(q,\sigma))
\]
for all state-symbol pairs in the last implication. At nonlast cells
require the conjunction
\[
 \operatorname{Copy}_a(r,c)\land\operatorname{Copy}_a(c,\ell)
       \land\operatorname{Copy}_a(d,d)\land\operatorname{Copy}_a(j,j).
\]
Along any selected complete segment this reads the actual neighbours,
and the presence of a unique head determines \(d\) throughout.

\smallhead{Branching}
Forbid rejecting states everywhere. A last cell in an accepting state
must satisfy \([a]\bot\). At a last cell with nonhalting information
\(d=d_0\), let \(\icrules(d_0)\) be the set of applicable rules.
Require
\[
 [a]\bigvee_{t\in\icrules(d_0)}(j=t)
 \qquad\text{and}\qquad
 \begin{cases}
   \icdia a\top &\text{in an existential state},\\
   \displaystyle\bigwedge_{t\in\icrules(d_0)}\icdia a(j=t)
       &\text{in a universal state}.
 \end{cases}
\]
Deterministic steps are existential steps with a single rule.

\smallhead{Initial tape}
Let
\[
 A=((\neg\icLast)?\icseq a)^*,\qquad
 P=A\icseq\icLast?\icseq a\icseq A.
\]
Thus \(A\) stays within a segment and \(P\) crosses exactly one segment
boundary. Write the explicit prefix as \(v_0,\ldots,v_{t-1}\),
including the head and boundary marker, with \(t=O(s+1)<B\).
At the root use the formula obtained by expanding
\[
 \icInit_t=[A](c=\icblank),\qquad
 \icInit_i=(c=v_i)\land[a]\icInit_{i+1}\quad(0\le i<t).
\]
Each suffix occurs only once. The zero-step case of \(A\) includes
the first blank itself.

\subsection{Comparing corresponding cells}\label{sec:flat}

Partition the \(m\) address bits into \(k\) nonempty groups
\(I_1,\ldots,I_k\). Let \(E_{i,v}\) be the conjunction saying that the
bits in \(I_i\) have values \(v\). Put
\begin{equation}\label{eq:flat}
 P_i=\bigcup_{v\in\{0,1\}^{I_i}}
             (E_{i,v}?\icseq P\icseq E_{i,v}?),\qquad
 \icSame=\bigcap_{i=1}^k P_i .
\end{equation}
In every structure, \(\icSame\) relates precisely the \(P\)-related
pairs with equal addresses. Each arm enforces equality on its group
at the two endpoints. Conversely one \(P\)-walk suffices for all
arms when the addresses agree.

For rule \(t:(q,\sigma)\mapsto(q',\tau,\delta)\), the new centre value
is a function \(F_t\) of the old triple. On a legal configuration the
entry with centre \((q,\sigma)\) becomes \((q',\tau)\) if \(\delta=0\)
and \(\tau\) otherwise. A plain centre \(v\) becomes \((q',v)\) if
the left neighbour carries the head and \(\delta=1\), or the right
neighbour carries it and \(\delta=-1\). All other plain centres are
unchanged. Complete this finite table arbitrarily on impossible inputs.
For each triple \(\mathbf v\) and rule \(t\), include the local clause
\begin{equation}\label{eq:update}
 ((\ell,c,r)=\mathbf v)\ \to\
 [\icSame]\bigl((j=t)\to(c=F_t(\mathbf v))\bigr).
\end{equation}
All equalities here expand into propositional tests or conjunctions
of propositions. With \(\Lambda\) the conjunction of all the local
requirements, the formula is
\[
 \Phi_{M,u}=\icZero\land(j=\mathsf{init})\land\icInit_0\land[a^*]\Lambda .
\]

\begin{lemma}\label{lem:flat}
For every grouping in \eqref{eq:flat}, \(M\) accepts \(u\) if and only
if \(\Phi_{M,u}\) is satisfiable. In that case it has a finite directed
tree model.
\end{lemma}
\begin{proof}
Replace each node of a finite accepting tree by its segment. Connect
each parent last cell to the first cell of each child. Label the
cells with the actual information and propagate the entering rule
throughout each child segment. Every \(P\)-walk ends in an immediate
child segment, so \eqref{eq:flat} and the genuine tape update verify
\eqref{eq:update}. The other conditions hold by construction.

Conversely, in any satisfying model follow internal edges to complete
the initial segment. The initial formula makes this the actual initial
configuration. Suppose we have selected a segment representing a legal
configuration. Choose one allowed successor at its last cell for an
existential choice and one for each rule for a universal choice.
Complete each selected child segment along any available internal
edges. For each address the suffix of the parent, the selected boundary
edge and the prefix of the child form a \(P\)-walk between cells of that
address. Hence \eqref{eq:update} forces the child cell by cell to be the
legal successor for its recorded rule. In particular it has exactly one
head and the correct value of \(d\).

Unfold these choices by their histories, allowing repeated model
vertices. The resulting computation tree is finitely branching and
has no infinite branch because of the clock. By K\"onig's lemma it is
finite. All leaves accept since rejection is forbidden.
\end{proof}

\begin{proof}[Lower bounds in \icthm{thm:main} and \iccor{cor:loop}]
For any language in \(\DEXPT\), apply \eqref{eq:CKS} with exponential
space and take \(m=p(s)+O(1)\) for a suitable polynomial \(p\).
Using \(m\) singleton groups gives length \(O_M(s+m\log(m+2))\)
including binary names. The machine table makes a constant number of
copies of \eqref{eq:flat}. This polynomial reduction already uses only
flat intersections of regular programs without converse.

For any language in \(\EXPT\) use polynomial alternating space, so
\(m=O(\log(s+2))\). Take just one group. Listing all \(2^m\) addresses
is polynomial and the resulting formula is in ordinary PDL. This gives
hardness for every stated width bound and both loop logics.
\end{proof}

\section{A linear encoding and time lower bounds}\label{sec:linear}

Numbering the address propositions costs a logarithmic factor. We now
use a fixed propositional alphabet for each fixed machine, representing
addresses spatially along the path. The beginning of one block and the
end of a later block expose the bits in the same order when read from
the two ends. This lets an intersection check one group of bits while
passing the remaining comparison to a single nested occurrence.

\begin{proposition}\label{prop:linear}
For \(M,u,m\) as above with \(m\ge2\), and \(1\le k\le m\), there is
an IPDL formula \(\Psi_{M,u,k}\) of width exactly \(k\) and length
\begin{equation}\label{eq:linear}
                         O_M(s+k\,2^{m/k})
\end{equation}
over one action and a fixed finite set of propositions. Its tests
are propositional. It holds on a finite directed tree if \(M\)
accepts \(u\), and satisfiability on any model implies acceptance.
The formula can be produced in time polynomial in its output length.
\end{proposition}

\subsection{One block per cell}

Replace every cell by a block of \(2m\) vertices. The first half
lists its address from low to high bit, the second half in reverse.
Use a single bit \(b\) at each vertex and six mutually exclusive and
exhaustive type propositions. The type word of one block is
\[
                 S\,F^{m-2}\,U\,V\,R^{m-2}\,E.
\]
Here powers are repetitions in a word. Write its letters as
\(T_0,\ldots,T_{2m-1}\) and set
\(\Delta_{2m-1}=T_{2m-1}\),
\(\Delta_i=T_i\land[a]\Delta_{i+1}\) for the preceding indices.
Require \(S\) at the root and globally
\[
  (S\to\Delta_0)\land(\neg E\to\icdia a\top)\land(E\to[a]S).
\]
Along every path starting at \(S\) a block can be completed and
cannot end early. The fields \(\ell,c,r,d,j\) are present everywhere.
The flags \(\icLast,\icZero\) are now separate propositions. Make all
these fields and flags constant along every edge with source
satisfying \(\neg E\), using both truth values for Boolean flags.

Put \(\icfw=S\lor F\lor U\). On the first half use \(h,z\) to remember
whether all earlier bits were one or all were zero, respectively.
Require
\begin{align*}
 S &\to h\land z,\\
 (\icfw\land\neg U)&\to
   \operatorname{Set}_a(h,h\land b)\land
   \operatorname{Set}_a(z,z\land\neg b),\\
 U&\to\bigl((\icLast\leftrightarrow h\land b)\land
            (\icZero\leftrightarrow z\land\neg b)\bigr),\\
 \icfw&\to\operatorname{Set}_{a^{2m}}(b,b\oplus h).
\end{align*}
The root must satisfy \(\icZero\). Along each selected complete block
the values at forward offset \(i\) satisfy
\(h_i=\bigwedge_{j<i}b_j\) and \(z_i=\bigwedge_{j<i}\neg b_j\).
Thus the flags have their intended meanings. The corresponding
forward positions in consecutive blocks are exactly \(2m\) steps
apart. The last clause increments the address modulo \(2^m\) on
every such walk.

To verify the reversed copy use the programs
\[
 Y_1=U?\icseq a\icseq V?,\qquad
 Y_{i+1}=Y_1\cup(a\icseq Y_i\icseq a).
\]
Require \(\icfw\to\operatorname{Set}_{Y_m}(b,b)\). From a forward
offset \(i\), the distance to \(U\) is \(m-1-i\). The next possible
\(U\) is farther away than the \(m-1\) available outer steps.
Consequently \(Y_m\) reaches precisely the mirror offset \(2m-1-i\)
on every continuation of that block. Its syntax tree has size \(O(m)\).
For example, when \(m=3\) and the address is three, the bit word is
\(110011\). The comparisons from the first three positions span
five, three and one edges, respectively.

\smallhead{Cell-level conditions}
Use the constant-length program
\[
                  C=((\neg E)?\icseq a)^*\icseq E?\icseq a .
\]
From an \(S\) vertex it leads exactly to the starts of the next
blocks. At \(S\) impose the nonlast successor requirement, neighbour
and control conditions, and branching conditions of
\icsect{sec:lower}, with \(C\) as the cell step. Write this conjunction
as \(\Lambda_{\rm cell}\). Write \(\icInit_0^C\) for the corresponding
initial formula, with \(((\neg\icLast)?\icseq C)^*\) in its blank suffix.
Thus prescribing the input uses \(O_M(s+1)\) symbols. The global
modality still uses \(a^*\) to cover the interior of every block.

\subsection{An address comparison from the two ends}

Let \(Z=E\land\icLast\) mark the end of a configuration and put
\[
 A_0=((\neg Z)?\icseq a)^*,\qquad
 P_0=A_0\icseq Z?\icseq a\icseq A_0.
\]
A \(P_0\)-walk crosses exactly one configuration boundary. For a
program \(X\) define
\begin{align*}
 H_0(X)&=X,\\
 H_{r+1}(X)&=(b?\icseq a\icseq H_r(X)\icseq a\icseq b?)\\
       &\quad{}\cup((\neg b)?\icseq a\icseq H_r(X)\icseq a\icseq(\neg b)?).
\end{align*}
By induction, \(x\,\iceval{H_r(X)}\,y\) holds precisely when there are
two walks
\[
 x=x_0\to\cdots\to x_r,\qquad y_r\to\cdots\to y_0=y
\]
with \(x_r\,\iceval X\,y_r\) and \(b(x_i)=b(y_i)\) for \(0\le i<r\).
Indeed the outer disjunction chooses the common value of the first
pair of bits and the two steps expose the remaining walks.

Cut the \(m\) positions into consecutive nonempty groups of lengths
\(r_1,\ldots,r_k\) differing by at most one. Define
\begin{equation}\label{eq:group}
\begin{aligned}
 K_k&=H_{r_k}(P_0),\\
 K_i&=H_{r_i}(a^*)\cap(a^{r_i}\icseq K_{i+1}\icseq a^{r_i})
                         &&(1\le i<k).
\end{aligned}
\end{equation}
At an \(S\) vertex use \eqref{eq:update} with \(\icSame\) replaced
by \(K_1\icseq E?\). This reads the old triple at the start of
the source block and the new centre and entering rule at the
end of the target block. Write \(\Lambda_{\rm upd}\) for these
conditions and \(\Lambda_{\rm bit}\) for the type, field, address,
propagation within a block and mirror requirements above. The
complete formula is
\begin{equation}\label{eq:psi}
\begin{aligned}
 \Psi_{M,u,k}={}&S\land\icZero\land(j=\mathsf{init})\land\icInit_0^C\\
    &{}\land[a^*]\bigl(\Lambda_{\rm bit}\land
       (S\to(\Lambda_{\rm cell}\land\Lambda_{\rm upd}))\bigr).
\end{aligned}
\end{equation}

The two implications below have different hypotheses. In the model
constructed from a computation we need to control every possible
intersection witness. In extracting a computation we need the
witnesses on the particular walks we select.

\begin{lemma}\label{lem:walks}
Suppose \(x_0,\ldots,x_L\) is a directed walk of length \(L\ge2m\)
such that \(b(x_j)=b(x_{L-j})\) for \(0\le j<m\) and the subwalk
from \(x_m\) to \(x_{L-m}\) witnesses \(P_0\). Then
\(x_0\,\iceval{K_1}\,x_L\). Conversely, on a tree directed away from
its root, every \(K_1\)-related pair is joined by a unique directed
path and this path has the stated properties.
\end{lemma}
\begin{proof}
Write \(d_i=\sum_{h<i}r_h\). For the given walk prove
\(x_{d_i}\,\iceval{K_i}\,x_{L-d_i}\) in decreasing order of \(i\).
At \(k\), use \(d_k+r_k=m\) and the characterization of \(H_{r_k}\).
At \(i<k\), the induction hypothesis and the two adjacent length
\(r_i\) walks witness the second arm of \eqref{eq:group}. The same
two walks, with the intervening walk viewed as an \(a^*\)-walk, witness
the first arm by equality of this group of bits.

For the converse, expand the second arm at each outer level and use
the innermost \(H_{r_k}(P_0)\). This gives a directed walk of length
at least \(2m\) with the required middle. On a directed tree it is
the only directed path between its endpoints. At each level the walk
given by the first arm must agree with the corresponding subpath.
Consequently that arm verifies the required bits on this very path.
\end{proof}

\begin{proof}[Proof of \propn{prop:linear}]
Given an accepting tree, expand each cell of the model of
\iclem{lem:flat} to a block. The resulting finite directed tree satisfies
all local block and cell conditions. For an update from \(S\) to \(E\),
\iclem{lem:walks} identifies the tested path. Removing \(m\) steps on
each side leaves the walk from the source \(V\) to the target \(U\).
The removed parts lie within their respective blocks. Thus the path
crosses exactly one configuration boundary, and the mirror equalities
give equal addresses. The specified update holds.

Conversely, select successive blocks and configuration segments
as in \iclem{lem:flat}, using complete walks for the cell steps.
For each corresponding cell pair in successive selected segments
follow this walk from the source \(S\) to the target \(E\).
The increment and mirror conditions give equal paired bits.
After stripping the ends the remaining walk witnesses \(P_0\).
By the forward implication of \iclem{lem:walks}, the update box
therefore checks this pair. Other walks in the model may add further
pairs to the box. All selected pairs are checked, so the induction
on legal configurations and the termination argument apply unchanged.

Finally \(\iciw(H_r(X))=\iciw(X)\), and for either fixed base \(X\)
used here its expanded length satisfies \(L_{r+1}\le2L_r+O(1)\).
The second arm of \eqref{eq:group} contains \(K_{i+1}\) only once.
Hence \(K_1\) has width \(k\) and length
\[
 O\Bigl(m+\sum_i2^{r_i}\Bigr)=O(k\,2^{m/k}),
 \qquad
 \sum_i2^{r_i}\le k\,2^{\lceil m/k\rceil}\le 2k\,2^{m/k}.
\]
All other clauses have width one and combined length \(O_M(s+m)\).
Only constantly many copies of the comparison occur. This proves
\eqref{eq:linear}, including for the fully expanded syntax tree over
fixed names. Recursive output of these expressions takes polynomial
time in that length.
\end{proof}

\subsection{Applying the time hierarchy}

\begin{proof}[Lower bounds in \icthm{thm:quant}]
Use the deterministic multitape time hierarchy theorem \cite{AB}.
For the constructible \(D(s)\ge s\) below there is a language in
\begin{equation}\label{eq:gap}
                \icDT(2^{2D(s)})\setminus\icDT(2^{D(s)}),
\end{equation}
since \(2^D\log_2(2^D)/2^{2D}=D/2^D\to0\).
By \eqref{eq:CKS} it has an alternating machine using \(O(D(s))\)
space, including the halting clock.

For the full problem take \(D(s)=2^s\), \(m=s+O(1)\) and \(k=m\).
The output length in \eqref{eq:linear} is \(n=O(s)\).
A \(2^{2^{o(n)}}\)-time algorithm composed with the reduction would
decide the chosen language in time \(O(2^{2^s})\), contradicting
\eqref{eq:gap}.

For fixed \(k\ge1\) take \(D(s)=s^k\) and
\(m=k\lceil\log_2(s+2)\rceil+c_k\) for a large enough constant \(c_k\).
With \(k\) groups we have \(n=O_k(s)\). A \(2^{o(n^k)}\)-time algorithm
would decide the corresponding language within \(O(2^{s^k})\) time.
In both cases this includes the polynomial cost of the reduction.
\end{proof}

In particular a uniform bound \(2^{f(w)n^c}\) with finite \(f\) and
a constant \(c\) independent of width is impossible. Take an integer
\(k>c\) and the maximum of \(f\) over \(1,\ldots,k\).

\section{Conclusion}

The finite problem turns on which endpoint identifications survive
passage to finer finite quotients. Positive requirements can be
arranged in the free lift, while the reverse transitions give a finite
graph test for unavoidable identifications. The common refinement
argument permits both tests to be used on the same finite graph.
The procedure decides existence without estimating the order of a
separating quotient. A quantitative bound on the size of a smallest
finite model would require further work. For fixed width \(k\), a
second question is the optimal polynomial degree in the exponent
between the lower scale \(n^k\) and the upper bound \(n^{O(k)}\).

\appendix
\section{Stable images and minimality of exact markings}\label{app:stable}

There is an intrinsic interpretation of the augmented machines.
Fix the base graph and all its formula, position and action data,
but initially no markings. For any program and kernel put
\begin{equation}\label{eq:stable}
                 T_\rho(N)=\bigcap_{M\le N}\icproj M N R_\rho[M].
\end{equation}
As before, kernels are finite-index normal subgroups and all
intersections of matrices are entrywise. A triple of two positions and
a displacement in \(F/N\) survives in \(T_\rho(N)\) exactly when it
has a witness at every finer precision, possibly a different witness
at each precision.

\begin{lemma}\label{lem:attained}
For a fixed \(N\) and a finite list of programs there is a kernel
\(M_0\le N\) such that for every \(M\le M_0\) and each program on the
list,
\[
                     \icproj M N R_\rho[M]=T_\rho(N).
\]
\end{lemma}
\begin{proof}
The possible triples belong to the finite set \(X\times X\times F/N\).
For each missing triple of each program choose a kernel excluding it
in \eqref{eq:stable}. Intersect these kernels with \(N\).
By \eqref{eq:mon} each exclusion persists on refinement and each
surviving triple is present by definition.
\end{proof}

For union, composition, converse and star apply \iclem{lem:attained} to
the parent and its operands together. Compute the operation at this
one finer precision and project. By \iclem{lem:matrix} this is exactly
the corresponding operation on the stable images at \(N\).
For instance
\[
 T_{\alpha^*}(N)=\icproj M N(R_\alpha[M]^*)
              =\bigcup_{r\ge0}\bigl(\icproj M N R_\alpha[M]\bigr)^r
              =T_\alpha(N)^* .
\]
Intersection satisfies the following identity.
\begin{equation}\label{eq:stablemeet}
 T_{\alpha\cap\beta}(N)=
  \bigcap_{P\le N}\icproj P N\bigl(T_\alpha(P)\cap T_\beta(P)\bigr).
\end{equation}
For inclusion from the left, fix \(P\le N\) and choose \(M\le P\)
attaining both operand images at \(P\). A triple on the left has a
witness in the actual intersection at \(M\). Its projection to \(P\)
belongs to both stable images there. Conversely, \(T_\alpha(P)\) and
\(T_\beta(P)\) are contained in \(R_\alpha[P]\) and \(R_\beta[P]\),
respectively. Intersecting their common projections over all \(P\)
gives the desired inclusion by \eqref{eq:stable}.

\begin{theorem}\label{thm:stable}
For any admissible markings and all kernels \(N\),
\[
                     T_\rho(N)\subseteq\pi_N S_\rho.
\]
Exact markings give equality. They yield the least displacement
matrix \(S_\rho\) under entrywise inclusion among all admissible
markings of the fixed graph.
\end{theorem}
\begin{proof}
We derive the inclusion independently of \icthm{thm:common}.
For basic steps use their direct images. For the regular operations
and converse use the preceding identities, monotonicity and
\eqref{eq:assemble}. For an intersection the induction hypothesis
at all \(P\le N\) gives
\begin{align*}
 T_{\alpha\cap\beta}(N)
 &\subseteq\bigcap_{P\le N}\icproj P N
                       \bigl(\pi_P S_\alpha\cap\pi_P S_\beta\bigr)\\
 &=\pi_N(S_\alpha\cap S_\beta)
   =\pi_N U_{\alpha\cap\beta}\subseteq\pi_N S_{\alpha\cap\beta}.
\end{align*}
For the first equality every common element projects into every term.
In the other direction \iclem{lem:precision} gives a term attaining the
right side for each entry. With \iclem{lem:attained} this also proves
\icthm{thm:common} by a second route.

For exact markings, \iclem{lem:replace} gives
\(\pi_M S_\rho\subseteq R_\rho[M]\) for every \(M\le N\).
Projecting the same \(S_\rho\) back to \(N\) and intersecting proves
the reverse inclusion. Therefore the image of the exactly marked
matrix is contained in the image of every admissibly marked matrix
in every finite quotient. Each entry of the latter is in \(\clF\)
by \iclem{lem:component}. An element violating inclusion in \(F\)
would be separated from that entry by \iclem{lem:class}, contradicting
the inclusions in the finite quotients.
\end{proof}

\smallhead{Two strict inclusions}
In general
\[
       \pi_N R_\rho[\infty]\subseteq T_\rho(N)\subseteq R_\rho[N].
\]
Consider the displacement calculus on one position with elementary
moves labelled by distinct loop edges. Here letters denote the moves
directly. For \(\rho=(a\icseq a^*)\cap\icone\), no strictly positive
power of the free generator \(a\) is \(1\). In every finite quotient
the order of its image supplies such a power. The first inclusion
is strict. For \(\rho=a\cap b\) and \(N=F\), the two moves coincide
in the trivial quotient. A quotient of order two separating the
generators makes the stable image empty. The second inclusion is
strict. This also shows why the right side of \eqref{eq:stablemeet}
cannot in general be reduced to \(T_\alpha(N)\cap T_\beta(N)\).

\smallhead{Simultaneous refinement}
On a directed cycle of length \(d\) generated by \(a\), take a prime
\(p\) and put
\[
 K_p=(a^p)^*,\qquad D_p=K_p\cap(a\icseq K_p),\qquad
                    \rho_p=D_p^*\cap a .
\]
In \(\mathbb Z/d\mathbb Z\) the displacements of \(K_p\) form the
subgroup generated by \(p\). If \(p\nmid d\) this is the whole group
and \(\rho_p\) is \(a\). If \(p\mid d\) the subgroup misses its
translate by one, so \(D_p^*\) is the identity and \(\rho_p\) is empty.
The smallest cycle making \(\rho_2,\rho_3,\rho_5\) all empty has
length \(30\).

\section{A lower bound along varying widths}\label{app:width}

To relate the two parameters of \eqref{eq:linear}, fix a nondecreasing
integer function \(1\le k(s)\le s\) computable from unary \(s\) in
polynomial time and linear space. In the next statement \(k=k(s)\)
uses the source length \(s\), whereas \(n\) denotes the length of the
resulting formula.

\begin{proposition}
There is a constant \(C\ge1\) such that every deterministic decision
algorithm for finite satisfiability of IPDL takes time at least
\begin{equation}\label{eq:vary}
                  2^{(1+n/(Ck))^k}\ \ge\ 2^{(1+n/k)^{k/C}}
\end{equation}
on some instance of length \(s\le n\le Cs\) and width \(k(s)\) for
infinitely many \(s\). The same assertion holds for ICPDL.
\end{proposition}
\begin{proof}
Put
\[
     u(s)=\lceil k\log_2(1+s/k)\rceil,\qquad D(s)=2^{u(s)} .
\]
Then \(s+1\le D(s)\le2^{O(s)}\). Find \(u(s)\) by comparing
\((s+k)^k\) with \(2^j k^k\) for the least suitable integer \(j\).
These calculations take polynomial time and \(O(k\log(s+2))\)
bits besides the space for \(k\). For \(k\ge2\) this fits in \(O(D(s))\) space since
\(D(s)\ge(1+s/2)^2\) by the monotonicity in
\iclem{lem:count}. The case \(k=1\) is immediate. The exponential time
bounds in \eqref{eq:gap} are constructible by binary counting.

Choose a language in \eqref{eq:gap} for this \(D\). Use its fixed
alternating \(O(D(s))\)-space machine with \(m=u(s)+O(1)\), increasing
the constant to cover initialization and the clock. Since \(k\le s\)
we have \(m\ge k\). By \propn{prop:linear} the reduction has length
\[
           n=O\bigl(s+k\,2^{u(s)/k}\bigr)=O(s).
\]
The input is written out explicitly, so \(s\le n\le Cs\) for a
constant \(C\) depending on the reduction. For any decision algorithm
there must be infinitely many \(s\) for which some reduced instance
takes at least \(2^{D(s)}\) steps. Otherwise composing the algorithm
with the polynomial-time reduction would decide the language in
\(O(2^{D(s)})\) time. Since \(s\ge n/C\), this proves the first bound
in \eqref{eq:vary}. Concavity gives
\(\log(1+x/C)\ge\log(1+x)/C\) for \(x\ge0\), proving the second.
\end{proof}

\section*{Acknowledgement of AI assistance}

The author posed the question, directed the investigation and checked
the proofs in the detailed research manuscript. OpenAI's ChatGPT and
Codex were used in developing the proof constructions, searching the
literature, writing and running checks on finite examples, and drafting
the exposition and the \LaTeX{} source.

\end{document}